\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.13in,top=1.02in,bottom=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{23,62,95}
\usepackage[unicode,colorlinks,allcolors=inkblue,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Uniform Finite Regularity for Ivrii's Conjecture on Bounded Euclidean Billiards},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Periodic trajectories of Euclidean billiards at finite differentiability}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\mathrm d}
\newcommand{\Freg}{\mathcal F}
\newcommand{\Lreg}{\mathcal L}
\newcommand{\jet}{\mathcal J}
\newcommand{\first}{\mathfrak p}
\newcommand{\trans}{^{\mathsf T}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\trdeg}{tr.deg}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\SO}{SO}
\allowdisplaybreaks[1]

\title{Uniform Finite Regularity for Ivrii's Conjecture on Bounded Euclidean Billiards}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 16, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
Assuming five formal-optics results of Peng and Wu, we prove that for
every bounded planar domain with $C^2$ boundary the regular periodic
states form a null set, both on the collision section and for the
interior flow. The same holds for every bounded convex planar domain,
with regular collisions taken at points of unique support. In dimension
three $C^8$ suffices, and in every higher dimension we give a
computable differentiability bound independent of the period.
The main analytic step separates products of individual functions on
a measurable set of pairwise transverse projections. In the plane this
allows us to prolong continuous curvatures without differentiating them.
At a focal contact, reduction of the intervening optical path recovers
the position and tangent plane from first data. The resulting formal
return has positive action, contrary to the formal path theorem.
\end{abstract}

\section{Introduction}

Ivrii's conjecture concerns the dynamical hypothesis in the two-term
spectral asymptotics of~\cite{Ivrii}. Here we address the measure
question. We draw no spectral conclusion at the regularities below.

A regular periodic trajectory has finitely many collisions per period,
all transverse and specular, with open flights in the domain. At unit
speed we use volume times surface measure on $\Omega\times S^{d-1}$ and
Liouville measure on the outgoing collision section. Both give the
Lebesgue measure class in local coordinates.

\begin{theorem}\label{thm:main}
Assume the five formal-optics results specified below. For each $d\ge2$
there is a computable integer $k(d)$ such that for every bounded domain
$\Omega\subset\R^d$ with $C^{k(d)}$ boundary, the union of the regular
periodic sets over all periods is null on the section and for the
interior flow. One can take
\[
                     k(2)=2,\qquad k(3)=8 .
\]
In the plane the conclusion holds also for every bounded convex domain,
with only transverse collisions at points of unique supporting line
counted as regular.
\end{theorem}

\noindent\textit{Formal hypotheses.}
We use five inputs from the formal optics of Peng and Wu~\cite{PW}.
The first four enter the recovery of first data at focal contacts.
They are the incidence dichotomy with the free product
(Proposition~1.2 and \S 1.5), the common-ray lemma over a differential
background with unchanged constants (Lemma~4.1 and \S 3), the
reversible transports of marked jets (Proposition~2.3 and
\S\S 9.3, 9.6, 12.1, 13.4), and freeness of nonalgebraic ends
of reduced open words (Theorem~18.1(1)). The fifth, Theorem~B,
forces zero action for the full transverse formal identity on
oriented lines obtained at the end of the proof.

Theorem~\ref{thm:main} gives an affirmative answer to
Question~A.5 of~\cite{PW} under these inputs. Theorem~A there concerns
smooth tables. Theorem~A.1 there bounds the order of nondegeneracy
for fixed $(d,q)$. In the plane such orders are unbounded as the
period varies, by Callis~\cite[Theorem~1]{Ca}. Here the boundary
regularity is chosen before the period. We do not bound the order of
contact at an individual periodic state.

Glutsyuk and Kudryashov~\cite[Theorem~2]{GK} proved planar nullity
for period four at $C^4$. Their Conjecture~5 asks for a reduction
from positive measure to an open family on analytic walls, allowing
period-dependent regularity. Fierobe~\cite[Theorem~3.40]{Fi} gives
such a reduction for smooth local pseudo-reflective billiards.
Here formal mirrors suffice. Corollary~\ref{cor:exterior} excludes
the premise for regular itineraries on piecewise $C^{k(d)}$ walls
under our hypotheses.

Gutkin announced planar nullity for piecewise $C^3$ tables
\cite[Theorem~3]{Gu} and later reported an error in the
proof~\cite[\S 5.2 in the arXiv text]{GuS}. Section~\ref{sec:consequences}
also treats returns to the incoming oriented line in Plakhov's
invisibility problem. In every dimension Theorem~\ref{thm:nonfocal}
gives nullity at $C^2$ when every pair of contact positions gives
local coordinates, using only the formal path theorem.

\subsection{A dimension-only integer}
Put $m=d-1$, let $\N$ include zero, and write
$|\beta|=\sum_a\beta_a$ on $\N^m$, with $\le_{\rm cw}$ denoting
componentwise comparison. For $m\ge3$ put $s_j=4m^j$ and form a tree
by listing, from the empty sequence, all extensions
$(\beta_1,\ldots,\beta_l)$ with $|\beta_j|\le s_j$ and
$\beta_i\not\le_{\rm cw}\beta_j$ for $i<j$. Let $b$ be the last
nonempty level. There is no infinite branch, by successively extracting
subsequences nondecreasing in each coordinate. The tree has finite
branching, so unbounded depth would give such a branch by repeatedly
choosing a child of unbounded remaining depth. Set
\begin{equation}\label{eq:bound}
 N=\begin{cases}6&m=2,\\ s_{b+1}&m\ge3,\end{cases}
 \qquad k(d)=N+2\quad(d\ge3).
\end{equation}
For $m=2$ we examine one more layer than $N$, as explained in
Section~\ref{sec:prolong}. No cutoff $N$ is needed when $m=1$. These are sufficient bounds.
We impose no curvature sign or restriction on repeated visits.

\subsection{Why the period does not enter the bound}
At a contact, call the position and the tangent plane its \emph{first
data}. On a return set of positive measure we select a new contact only
when its position gives coordinates on phase space together with
\emph{each} previously selected position. Failure is a
focusing condition, possibly in just one direction. A determinant then
makes the position algebraic over the preceding \emph{second} data.
Simply iterating this observation would cost derivatives at every step.

We replace the prefix by a formal optical family, recover the new
\emph{first} data there and transfer their algebraicity back to the
measured set. We then discard the formal family. Thus every prefix
starts with the same regularity. Only in formal families do we
interchange reflections.

Constructing such a family requires some care. For example, the
differential of a planar word can contain products of continuous
curvatures at several sites. Differentiating them on a return set would
already exceed $C^2$. We prove that on pairwise transverse projections,
products of individual functions independent over their own $C^1$
functions remain independent over phase $C^1$ functions. The proof
uses cancellation of large difference quotients even on compact sets
with gaps at every scale. In one graph variable this permits a free
choice of higher derivatives. In several variables we separate the
coefficient fields and resolve the compatibility of mixed derivatives
one scalar graph at a time.

Section~\ref{sec:transverse} proves the separation result.
In the plane, Section~\ref{sec:plane} leads directly to
Section~\ref{sec:taylor}. Sections~\ref{sec:separate}--\ref{sec:assembly}
supply the corresponding construction in higher dimensions.
In both constructions the field of common constants stays unchanged.
This is what permits a conclusion over real constants in the formal
model to give a relation over the original measured constants.

\subsection{Formal inputs and conventions}\label{sec:inputs}
Both end freeness and the action obstruction rely on the joint induction
in~\cite[\S 18.1]{PW}. Differentiating the action of a formal identity
gives only its constancy, not its vanishing.

For a position $P$ and a nonzero normal $n$, the reflection of a direction
is
\begin{equation}\label{eq:reflect}
               v\longmapsto v-2\frac{v\cdot n}{n\cdot n}\,n .
\end{equation}
Write $R_P$ for the corresponding \emph{affine} reflection fixing the
tangent hyperplane at $P$.

\begin{theorem}[Formal path theorem, {\cite[Theorem B]{PW}}]\label{thm:formal}
Start with all $2m$ parameters of a line near a prescribed oriented line.
Intersect successively and transversely with a finite list of real formal
hypersurface graphs, reflecting at each step. The reference lines and
contacts must agree at the centers of substitution. Each occurrence uses
its own jet. Allow a final fixed Euclidean isometry $X\mapsto OX+t$.
If the resulting oriented line map is the formal identity, then the action satisfies
\[
        \sum_{i=1}^q (u_{i-1}-u_i)\cdot P_i-(Ou_q)\cdot t=0,
\]
where $u_{i-1},u_i$ are the incoming and outgoing unit directions at $P_i$.
Signed flights and coincident marks are allowed.
\end{theorem}

By the algebraic-path theorem~\cite[Theorem~12.1]{PW}, a regular word
of real algebraic hypersurface reflections acting identically on oriented
lines has zero signed length. We use the word and power conventions of
its proof (\cite[\S 12.1]{PW}), not an application of that theorem to
nonalgebraic graphs. Theorem~\ref{thm:formal} is the obstruction we use
for the final word.

\begin{definition}[Incidence and path fields]\label{def:fields}
In the formal argument we work in the fraction field of the phase series,
complexified when taking fields of algebraic relations. A mark $A$ on a
ray $L$ consists of its position and all individual graph jets there.
In graph coordinates $X$ the entries $f_\beta$ satisfy
$\dd f_\beta=\sum_a f_{\beta+e_a}\dd X_a$, including the height
$f_0$. Require transversality and a nonisotropic normal. Write $\jet_A$
for the field over $\C$ of this position and the individual jets.
The mirror label is their ideal of polynomial relations, with the rational
identifications under changes of graph coordinates. A mirror is
\emph{algebraic} if its position satisfies a nontrivial polynomial over
$\C$. Its position closure is then a hypersurface, since $X$ has rank $m$.

Let $K_L$ be the rational function field of the unoriented line $L$.
The incidence field is $K_L\jet_A$. The full field $E_W$ of a path $W$
is generated by its input line and all its marks, without adjoining unit
directions. It includes all its lines by~\eqref{eq:reflect}. An empty
path has just its line field. A mark on $L$ is \emph{free over} a
differential background $E\supset K_L$ if multiplication gives an injection
\[
                    E\otimes_{K_L}(K_L\jet_A)\longrightarrow E\jet_A .
\]
\end{definition}

In the ray chart $X=b+az$ the position is determined by its height $y=z$.
Use axes in which the wall is also a graph. The path fields are stable
under the coordinate derivatives of any of their rays. Indeed
$y=f(b+ay)$ gives $\partial_{b_j}y=f_j/(1-\nabla f\cdot a)$ and
$\partial_{a_j}y=y\partial_{b_j}y$. The graph identities and the
reflection formula give the other derivatives. Changing ray variables
uses the inverse Jacobian, nonsingular by reversibility. These conventions
also apply after recentering at the generic point by formal Taylor
expansion, as in~\cite[\S\S 1.3--1.7, 2.1]{PW}.

\begin{proposition}[Incidence dichotomy and free product]\label{prop:incidence}
In the preceding setting let $E$ contain $K_L$ and be stable under its
coordinate derivatives, in the common formal field with constants $\C$.
If $y$ is algebraic over $E$, then $E\jet_A=E(y)$ is finite over $E$.
If $y$ is transcendental over $E$, the adjunction is free over $E$.
A nonalgebraic mirror has transcendental height over its bare line field.
\end{proposition}

Here we combine the proposition ``Dichotomy for a new impact''
in~\cite[Proposition 1.2, \S 1.4]{PW} with the tensor injection in
\cite[\S 1.5]{PW}. For the last assertion, $(X,a)$ are independent
local parameters by transverse incidence, with intercept $X-ay$.
Expanding in the direction variables shows that $a$ is algebraically
independent over the position field. A nonalgebraic position has
transcendence degree $m+1$, so adjoining the direction gives degree
$2m+1$, one more than the line field. Conversely an algebraic mirror
has algebraic intersection with a generic line and its jets follow by
implicit differentiation at the generic point.

We will state the common-ray and reduced-path inputs where we use them in
Section~\ref{sec:focal}, including the precise interchanges. We give the
differential-algebra arguments for Taylor independence and real
specialization in Section~\ref{sec:taylor}, distinguishing the injectivity
we need from specialization preserving finitely many signs.

\section{From a return set to measured data}\label{sec:measured}

\subsection{The section and the flow}
For now suppose the walls are $C^{k(d)}$. Write $k=k(d)$ and let $\nu$ be the inward unit normal. On the section
\[
 \Sigma=\{(P,u)\in\partial\Omega\times S^{d-1}:u\cdot\nu(P)>0\}
\]
the measure is $\dd\mu=(u\cdot\nu(P))\,\dd\sigma(P)\,\dd\omega(u)$,
where the factors are the two surface measures. Let $\tau(P,u)$ be the
first subsequent boundary time. It is positive and bounded by the
diameter. On flights ending transversely, it is locally $C^k$ in the
boundary and direction parameters. This follows from a defining function at the far
end, transversality at both ends and positive distance of each compact
middle segment from the closed boundary. This proves persistence of the
\emph{first} hit without convexity. Reflection uses a $C^{k-1}$ normal.
Thus the collision map $B$ and its inverse on regular branches are
$C^{k-1}$, the inverse being obtained by reversal.

For a measurable set $Z$ of regular periodic section states, the map
\[
     (P,u,t)\longmapsto(P+tu,u),\qquad 0<t<\tau(P,u),\quad (P,u)\in Z,
\]
is one-to-one since the first boundary point in backward time recovers $P$. In
boundary coordinates its absolute spatial Jacobian for fixed $u$ is
$u\cdot\nu(P)$ times the surface Jacobian, by adjoining the column $u$
to the tangent columns. The image therefore has measure
$\int_Z\tau\,\dd\mu$, by change of variables on countably many regular
charts. For the union of regular periodic section states this image is
exactly the interior regular periodic set. Positivity of $\tau$ gives
equivalence of the two null assertions. The same conclusion for variable
nonzero speeds follows by polar coordinates, since only the time
parametrization changes.

\subsection{A fixed itinerary}
Suppose that a regular fixed set of $B^q$ has positive measure. These
sets are measurable by the local description above. Period one would
require a positive straight flight from a point to itself, so $q\ge2$.
We take the $q$ actual reflections of the polygon, without adding a copy
of the first one. At each cut the oriented line of the flight gives local
coordinates, by transverse intersection and reversal. We may thus start
immediately before reflection one and use $s=(a,b)$ in the line chart
$X=b+az$, retaining the sign of travel separately. The section measure
has a positive continuous density in this chart.

By a countable cover we can work on a set $S$ of positive finite
Lebesgue measure in a bounded chart, with fixed graph charts at the
successive hits. Shrink so that the lengths, absolute normal pairings and
absolute values of the chart denominators are bounded away from zero.
All fixed frames can be taken in $\SO(d)\cap\Q^{d\times d}$ and origins
in $\Q^d$. Indeed the required choices are open, and rational plane
rotations are dense among plane rotations by the rational parametrization
of the circle. Products give density in $\SO(d)$. In particular no
transcendental frame constants will need to be transported by the real
specialization.

In these charts write
\begin{equation}\label{eq:data}
 P_i=o_i+O_i(X_i,f_i(X_i)),\qquad
 z_{i,\beta}=(\partial^\beta f_i)(X_i),\qquad
 \first_i=(X_i,z_{i,0},(z_{i,e_a})_{a=1}^m).
\end{equation}
Thus $\first_i$ is equivalent to the position and tangent hyperplane by
rational formulas. Data through order $l$ include $X_i$ and the entries
with $|\beta|\le l$. The phase maps of positions and rays are at least
$C^{k-1}$. Each $\dd X_i$ has rank $m$ since the section there has
position and incident direction as local coordinates. Repeated visits
need not use the same axes.

\subsection{Fields on a set of positive measure}\label{sec:germs}

On open sets we use the local function classes
\[
 (\Freg,\Lreg)=
 \begin{cases}
 (C^1,C^0),&m=1,\\
 (C^2,C^1),&m\ge2.
 \end{cases}
\]
Take an ultrafilter on the Boolean algebra of
measurable subsets of $S$ modulo null sets. A filter set means a
representative of a member of this ultrafilter and has positive measure.
Identify measurable functions if they agree almost everywhere on a
filter set. These germs form an ordered field. A nonzero germ
is nonzero on a filter set, and exactly one sign holds there after
restriction. Throughout, a piecewise representative may use a countable
measurable partition of a filter set with representatives on open
neighborhoods of the pieces. We never require a cell of such a partition
to be a filter set.

Let $F$ and $L$ be the subfields of piecewise $\Freg$ and $\Lreg$ phase
functions, respectively. Division is local on nonzero denominators.
Differentiation maps $F$ into $L$ and, when $m\ge2$, $L$ into measurable germs. Indeed, at a
density point in a zero set a differentiable function has zero
differential, since a nonzero differential would exclude a cone of
positive density. Apply this on common refinements, also to the first
derivatives. When $m\ge2$ the second partials of elements of $F$ commute.

The field $c=\{f\in F:\dd f=0\}$ need not consist of scalar germs.
It is real closed. A positive element has a positive square root by
composition. For a polynomial of odd degree over $c$ choose an irreducible
factor of odd degree. Its discriminant is nonzero by separability.
On a filter set its representative has a simple real root at every
point. The implicit function theorem on the representative pieces and a
countable subcover give a piecewise $\Freg$ root. Its derivative vanishes
by the equation. This proves real closedness by the square-root and
odd-degree criterion of Artin--Schreier~\cite[Ch.~2, \S 2.1, p.~34]{BPR}.

Read the word in order, selecting $i$ if
\begin{equation}\label{eq:select}
                 \rank\dd(X_j,X_i)=2m
             \quad\text{for every earlier selected }j .
\end{equation}
All tests are over the measured field, hence hold pointwise almost
everywhere on a filter set. The first site is selected. With
$D_j=c(s,\first_1,\ldots,\first_j)$ and $D_0=c(s)$, the assertion
to be proved by induction is
\begin{equation}\label{eq:triangular}
    \text{if $i$ is unselected, then $\first_i$ is algebraic over $D_{i-1}$.}
\end{equation}
The reference to the \emph{preceding} field will be important in
differentiating the positions.

\subsection{The pencil at a pair of contacts}\label{sec:pencil}
The following test applies to the measured first differentials, and
also to formal rays over a real formal fraction field. Use the ray just
after a mark $A$ and the ray just before a later mark $B$. Write $I$ for
the intervening reflections and $S_I$ for the differential of their
ray map, using the first of these rays as independent variable.

\begin{lemma}[Pencil test]\label{lem:pencil}
If the joint position differential of $A,B$ has rank less than $2m$,
then the position of $B$ is algebraic over the position of $A$, the two
bounding rays and the entries of $S_I$. Computing $S_I$ requires at most
second data of the intervening contacts. The test is unchanged by
replacing the middle by an equal formal ray map.
\end{lemma}

\begin{proof}
The kernel of the position differential is the tangent space to the
pencil of lines through the contact, by transverse incidence. Thus the
image by $S_I$ of the pencil at $A$ meets the pencil at $B$ nontrivially
at the tangent level. Normalize the ray directions and choose orthonormal
transverse frames, all at most algebraic choices over the real data.
For a unit direction $u$ choose a base point $O$ on the ray by a fixed
transverse hyperplane. Use tangent coordinates $(x,v)$, the projection
of $\delta O$ onto $u^\perp$ and the variation $\delta u$. In these
coordinates $\dd(u\cdot\dd O)$ pairs displacement and direction by the
standard skew form, since the longitudinal part drops out. Replacing
$O$ by $O+tu$ leaves $\sum_j\dd u_j\wedge\dd O_j$ unchanged by
$u\cdot\dd u=0$. At a single reflection use the contact coordinates
and the incident direction as parameters. The position $P$ is $C^2$
and both unit directions are $C^1$, so
\[
 \sum_j\dd(u_{\rm out}-u_{\rm in})_j\wedge\dd P_j
 =\dd\big((u_{\rm out}-u_{\rm in})\cdot\dd P\big)=0
\]
by the reflection law. Thus $S_I$ preserves the form by composition
of first differentials. This computation also holds formally. Pencils
are Lagrangian, as is the image of the pencil at $A$.

Write a basis of that image as the columns of
$\left(\begin{smallmatrix}C\\D\end{smallmatrix}\right)$ in the
output frame. The pencil through $O+tu$ is $x+tv=0$, so the coordinate
of $B$ satisfies
\begin{equation}\label{eq:pencil}
                       \det(C+tD)=0 .
\end{equation}
This polynomial is not identically zero. Indeed $C\trans D=D\trans C$
and $C\trans C+D\trans D$ is positive definite by full column rank over
an ordered field. Thus
$(C\trans-\mathrm i D\trans)(C+\mathrm iD)=C\trans C+D\trans D$ is
invertible. This proves algebraicity, even at a multiple root. We will
differentiate separable minimal equations, not~\eqref{eq:pencil}.
Implicit intersection uses the position and tangent plane. Differentiating
\eqref{eq:reflect} once uses the second graph derivatives. This gives
the asserted order and proves the last statement by equality of the
ray differentials.
\end{proof}

\subsection{What is needed from a prefix}\label{sec:goal}
Fix a nonempty prefix of length $p$ satisfying~\eqref{eq:triangular}.
Write $\mathcal I$ for its selected sites, $D=D_p$ and
\[
 T=D(z_{j,\beta}:1\le j\le p,\ |\beta|=2).
\]
The intermediate rays lie in $D$, by the rational formula for reflection.
While $D\subset F$, in the plane $T$ need only lie in $L$.

\begin{proposition}[Differential realization of a prefix]\label{prop:prefix}
There is an ordered field with $2m$ commuting derivations $\delta_t$
and common constants exactly $c$, containing the measured field $T$.
On $D$ the derivations give the measured phase partials, in particular
$\delta_t s_j=\mathbf1_{t=j}$. Any finite list of entries in $F$
algebraic over $T$ can be included with their measured first derivatives.
More precisely, the prescribed measured elements and derivatives
are included together as an ordered subfield generated by those germs.
\end{proposition}

We prove the proposition separately for one and several graph variables.
Only first derivatives of the first data and of the additional list
are prescribed. This distinction matters for continuous curvature.

\section{Separation on a transverse measurable set}\label{sec:transverse}

Let $E$ be a measurable subset of positive measure of a ball in $\R^{2m}$ and
$X_i$ a finite family of $C^1$ submersions to $\R^m$. Require
$(X_i,X_j)$ to be a local diffeomorphism whenever $i\ne j$.
We work up to null sets. A conclusion on pieces means on a countable
measurable partition, with representatives on open neighborhoods of
the projected pieces. It suffices to find one positive piece inside
every positive subset. Indeed take a sequence of countable unions
approaching the supremal measure, combine them and remove overlaps.

\subsection{Large differences on a compact set}

The following cancellation will be used with \emph{no} lower density
bound at the points being compared. In particular there is no rate in
the density theorem to be paid for by a modulus of continuity.

\begin{lemma}\label{lem:gaps}
Let $f_i$ be continuous vectors on compact sets $U_i\subset\R^m$ and put
\[
 \omega(r)=\max_i\sup\{|f_i(x')-f_i(x)|:x,x'\in U_i,\ |x'-x|\le r\}.
\]
Fix $0<\theta\le1$. If $\omega(r)/r^\theta$ is unbounded, there are
$r\downarrow0$ along which this ratio tends to infinity and
\begin{equation}\label{eq:record}
 \omega(t)\le (t/r)^\theta\omega(r)\qquad(t\ge r).
\end{equation}
Along these scales the functions
\begin{equation}\label{eq:weak}
 Q_{i,r}(z,h)=\mathbf1_{U_i}(z)\mathbf1_{U_i}(z+rh)
       \frac{f_i(z+rh)-f_i(z)}{\omega(r)}
\end{equation}
(with zero used outside the indicated pairs) tend weakly star to zero
in $L^\infty$ for $h$ in any bounded ball and $z\in\R^m$.
\end{lemma}

\begin{proof}
Maximize the ratio over $t\ge\epsilon$ and let $\epsilon\downarrow0$.
Compactness gives upper semicontinuity of $\omega$, and the ratio tends
to zero at infinity. This gives~\eqref{eq:record}, a uniform bound on
\eqref{eq:weak} for bounded $h$, and $r/\omega(r)\to0$.

Fix $h\ne0$ and slice parallel to $h$. On each line with nonempty
compact slice $K$ of $U_i$, interpolate $f_i|_K$ linearly across the
bounded gaps and constantly on the two exterior rays. Call the extension
$F_K$. Every increment of length at most $|h|r$ is bounded by
$C_h\omega(r)$. On a gap of length $l\ge r$ the slope is at most
$\omega(l)/l\le\omega(r)/r$, and a shorter gap costs at most
$\omega(r)$. If the increment meets $K$, split it at the first and last
points of $K$ and use~\eqref{eq:record} between those points.

Against a smooth compactly supported test on the line the integral
of the full translated difference of $F_K$, divided by $\omega(r)$,
is $O(r/\omega(r))$ by translating the test. Off $K$ the normalized
difference tends pointwise to zero, since every fixed gap is affine.
Its integral there tends to zero by the uniform bound. The points of
$K$ translated outside $K$ cost $o(1)$ by translation continuity of
$\mathbf1_K$ in $L^1$. This proves the assertion on the slice.
Apply dominated convergence first across lines and then in $h$ to the
original measurable differences, and approximate $L^1$ tests by smooth
tests. The assertion at $h=0$ is automatic.
\end{proof}

\subsection{An implicit regularity lemma}

Classical regularity arguments for functional equations often use a
free auxiliary variable, as in J\'arai's Lie group theorem~\cite[Theorem~4]{Ja}.
Here the available values of that variable can change with the target
point, and several samples may be needed to determine the unknown vector.
Consider an equation
\begin{equation}\label{eq:system}
 \Phi\big(s,f_1(X_1(s)),\ldots,f_n(X_n(s))\big)=0\qquad(s\in E)
\end{equation}
where $\Phi$ is a vector of polynomials in the individual vectors with
locally $\theta$-H\"older phase coefficients ($\theta=1$ means Lipschitz).
Write $B_i$ for its derivative in the $i$th vector, evaluated at the
given solution. In local coordinates $(x,y)=(X_i,y)$ put
$E_x=\{y:(x,y)\in E\}$. Our rank condition requires that for almost every $x$ with $|E_x|>0$,
\begin{equation}\label{eq:hered}
 \bigcap_{y\in Y}^{\rm ess}\ker B_i(x,y)=\{0\}
     \quad\text{for every measurable }Y\subset E_x,\quad |Y|>0 .
\end{equation}
Here the left side consists of vectors killed almost everywhere on $Y$.
For example, the single row $(1,y)$ in a one-dimensional fiber
detects both columns on every positive part, although it has rank
one at every point. The condition survives restriction. One may localize in any countable
family of submersion charts, since fiber null sets are unchanged.

\begin{lemma}\label{lem:implicit}
Under~\eqref{eq:hered}, measurable finite $f_i$ solving~\eqref{eq:system}
are individually $\theta$-H\"older on pieces. For $\theta=1$ they admit
individual $C^1$ representatives on pieces.
\end{lemma}

\begin{proof}
Work inside any positive subset. Take Borel representatives and localize
to bounded charts compactly inside larger charts on which all pair
changes are one-to-one with bounded Jacobians and inverse Jacobians.
Bound the $f_i$ by restriction. In particular for fixed $x$ the maps
$y\mapsto X_j(x,y)$, $j\ne i$, are diffeomorphisms onto their images
with uniformly bounded inverse derivatives.

\smallskip\noindent\emph{Uniform sections.}
Cycle through the charts, deleting each section of volume less than
$c_0$. Each deleted marginal point is charged at most once per chart.
The total measure lost is bounded by $c_0$ times a fixed sum of marginal
volumes weighted by the Jacobian bounds. For $c_0>0$ small the decreasing
limit still has positive measure and its non-null sections have volume
at least $c_0$ almost everywhere, by continuity from above. Denote this
set again by $E$.

Choose compact sets $U_i$ in the surviving marginals with arbitrarily
small marginal loss. We can ensure that $f_i$ is continuous on $U_i$
and $x\mapsto\mathbf1_{E_x}$ is continuous there in $L^1(\dd y)$ by
Lusin's theorem. The latter map is measurable by approximation by
simple rectangles. Impose the equation almost everywhere on each
retained section. For some $\lambda>0$ we can also require
\begin{equation}\label{eq:gram}
 \int_Y B_i(x,y)\trans B_i(x,y)\,\dd y\ \ge\ \lambda I
          \qquad (x\in U_i,\ Y\subset E_x,\ |Y|\ge c_0/2).
\end{equation}
Indeed for each good $x$, the volume on which $|B_i(x,y)v|<\delta$
in $E_x$ tends to zero uniformly in unit vectors $v$. Otherwise take
a convergent subsequence of unit vectors and use boundedness and
\eqref{eq:hered}. Test a countable dense set of vectors, then halve the
threshold to obtain a measurable choice giving volume at most $c_0/4$.
Take a common positive threshold outside an arbitrarily small marginal
loss. This gives~\eqref{eq:gram}.

For $x\in U_i$ put
\[
 Y(x)=\{y\in E_x:X_j(x,y)\in U_j\text{ for all }j\ne i\}.
\]
We can ensure $|Y(x)|\ge3c_0/4$ for \emph{every} such $x$. First exclude
the exceptional marginal points for which other projections can lie off
their surviving marginals on positive parts of $E_x$, a null exception
by Fubini. The further loss is bounded uniformly by a fixed multiple
of the omitted marginal volumes by the pair changes. The simultaneous
phase restriction has positive measure. Moreover $\mathbf1_{Y(x)}$
is continuous in $L^1$ on $U_i$. For the factors
$\mathbf1_{U_j}(X_j(x,y))$ this follows by approximating the indicators
in $L^1$ by continuous functions and using the same Jacobian bounds.
All section indicators are extended by zero. One may use a common
coordinate box at the target, shrinking the initial charts as needed.

\smallskip\noindent\emph{Comparison at two points.}
If the asserted H\"older bound fails, take the scales of
Lemma~\ref{lem:gaps} and, after passing to a subsequence, fix an $i$
and $x,x'\in U_i$ depending on $r$ with
\[
 |x'-x|\le r,\qquad |f_i(x')-f_i(x)|=\omega(r).
\]
We may assume $x\to x_*$ and $(x'-x)/r\to a$.
For $y\in Y(x)$ put $y'=y+rv$, averaging $v$ with a smooth probability
density $\eta$ supported in the unit ball. Except on a set of
$\dd y\,\eta(v)\dd v$ measure $o(1)$, both $(x,y')$ and $(x',y')$
satisfy the equation on the retained set. This follows from uniform
$L^1$ continuity of $\mathbf1_{Y(x)}$ and uniform translation continuity
of this compact family in $L^1$.

Subtract the equations on these good pairs and linearize the polynomial
in its vector arguments at $(x,y)$ with the original values. All vector
increments are $O(\omega(r))$ by~\eqref{eq:record}, and the error is
$O(\omega(r)^2+r^\theta)=o(\omega(r))$. Multiply by $B_i(x,y)\trans$
and integrate. For $j\ne i$ put $Z=X_j$ in this chart and set
\[
 D_j(t,y,v)=
 \frac{f_j(Z(t,y+rv))-f_j(Z(x,y))}{\omega(r)}
 \quad(t=x,x'),
\]
using zero when the shifted argument is outside $U_j$. These quantities
are uniformly bounded on $y\in Y(x)$. Thus we can restore the discarded
pairs in the linearized relation at normalized cost $o(1)$, obtaining
\begin{align}\label{eq:compare}
 G_x\frac{f_i(x')-f_i(x)}{\omega(r)}
 &=-\sum_{j\ne i}\int_{Y(x)}\! B_i\trans B_j
     \int\!\big(D_j(x',y,v)-D_j(x,y,v)\big)\eta(v)\,\dd v\,\dd y+o(1),\\
 G_x&=\int_{Y(x)}B_i\trans B_i\,\dd y .\notag
\end{align}
The matrices on the right are evaluated at $(x,y)$.

\smallskip\noindent\emph{Testing the differences.}
For either $t$ change variables from $(y,v)$ to
\[
 z=Z(x,y),\qquad h=\frac{Z(t,y+rv)-Z(x,y)}{r}.
\]
Then $D_j=Q_{j,r}(z,h)$. We verify that its matrix weights converge
in $L^1$, so the weak convergence in Lemma~\ref{lem:gaps} applies.
For fixed $y$ the second change differs in $C^1$ in $v$, uniformly on
$|v|\le2$, by $o(1)$ from
\[
 v\longmapsto Z_x(x,y)(t-x)/r+Z_y(x,y)v .
\]
The pushforwards of $\eta$ thus differ by $o(1)$ in $L^1$ uniformly in
$y$. Indeed compose with the inverse affine map and cut off the
$C^1$ perturbation of the identity outside the support, within $|v|<2$.
The Jacobian formula for this near-identity diffeomorphism gives the
estimate. The affine densities have common bounded support and vary
continuously with the displayed parameters.

For the first change, the weights
$\mathbf1_{Y(x)} B_i(x,y)\trans B_j(x,y)$ converge in $L^1(\dd y)$
to those at $x_*$. On the common part of the sections use continuity
of the individual functions on the compact marginals, and on their
difference use boundedness. Including the affine densities preserves
this convergence in $L^1(\dd y\,\dd h)$. Finally pushing these weights
by $y\mapsto Z(x,y)$ preserves convergence in $L^1$. To see this, replace
the weights by their limit, then approximate it by continuous functions
compactly supported inside the larger chart and use the inverse
Jacobian formula. This proves the assertion about the tests.

The right side of~\eqref{eq:compare} tends to zero. The left side has
norm at least $\lambda$, a contradiction. For $\theta=1$ extend the
individual Lipschitz functions componentwise and use Rademacher's
theorem. On countably many compact subsets covering almost all of
each marginal the derivatives are continuous and the first-order
remainders are uniformly $o(|h|)$, by Lusin's and Egorov's theorems.
Whitney's extension theorem~\cite{Wh} gives the $C^1$ representatives.
Marginal null sets pull back to phase null sets by submersion.
\end{proof}

\subsection{From rank to independence}

We give the rank selection argument, since it also handles products.
For a bounded measurable matrix $B(x,y)$, its essential row span over
$E_x$ is the image of $\int_{E_x} B\trans B\,\dd y$. A useful observation
is the following. If on a positive measure of sections there is a
positive part with row span of dimension less than $r$, this rank drop
can be realized on a measurable phase subset of positive measure.
Indeed on any such part one can sample at most $r-1$ points whose
stacked rows attain its essential span, with positive product measure
of tuples of some length. Until the span is reached, a new sample
increases the rank on a positive set. Include the empty tuple.
For a tuple in the section the tests that its rank is less than $r$
and that a positive part has rows in its span are measurable by minors
and Fubini. Thus a fixed tuple works on a positive measure of sections,
and restricting to the rows in its span proves the observation.
Pointwise positive rescaling makes any finite matrix bounded if needed.

\begin{theorem}[Transverse products]\label{thm:products}
In the germs of Section~\ref{sec:germs}, let $F_1$ consist of piecewise
$C^1$ phase functions. Let $J_i^1$ and $L_i^0$ consist of individual
functions of $X_i$ that are piecewise $C^1$ and piecewise continuous,
respectively, with partitions in phase space. For pairwise transverse
$C^1$ submersions, multiplication gives an injection
\[
 \bigotimes_{i} \big(F_1\otimes_{J_i^1}L_i^0\big)
            \lhook\joinrel\longrightarrow \text{measured germs on }E\qquad\text{(outer tensor product over }F_1\text{)}.
\]
\end{theorem}

\begin{proof}
Take finite columns $v_i$ of elements independent over $J_i^1$.
A nontrivial relation among their products gives a multilinear form
$P_s$ with $C^1$ coefficients, pointwise nonzero and satisfying
$P_s(v_1(X_1),\ldots,v_n(X_n))=0$ on each piece of a filter set.
We show that on subdivisions there is a nonzero individual $C^1$
row annihilating one column.

Within an arbitrary positive piece, allow further restriction to a
positive subset and choose measurable subspaces $W_i(x)$ containing
$v_i(x)$ such that
\begin{equation}\label{eq:spaces}
           P_s\big|_{\prod_i W_i(X_i(s))}=0 .
\end{equation}
Maximize the sum of their constant dimensions, starting with the
spans of the $v_i$. Dimensions can be fixed by finite partition.
At least one space is proper. Use fixed coordinate splittings in
which the spaces are graphs of matrices $f_i(x)$, localizing at
nonzero minors. Then~\eqref{eq:spaces} on the graph bases is a
polynomial system of the form~\eqref{eq:system}.

At site $i$ contract $P_s$ with all choices of the other graph basis
vectors, leaving the $i$th slot in the fixed complement. The resulting
rows have full essential span on every positive part of almost every
section. Otherwise the preceding observation gives a positive subset
on which they kill a common nonzero vector of the complement depending
measurably on $x$ (solve by a fixed minor). Adjoining this vector to
$W_i(x)$ preserves~\eqref{eq:spaces} by multilinearity, contrary to
maximality. Varying one graph column at a time gives exactly these
contractions in separate blocks of the derivative in $f_i$. Thus
\eqref{eq:hered} holds. Fixed spaces of dimension zero or full dimension
have no graph variables.

Lemma~\ref{lem:implicit} makes all the graph matrices individual $C^1$
on pieces. A proper graph gives the required nonzero annihilating row.
Pass to a countable partition as at the start of this section. There
are only finitely many choices of site, so one site works on a filter
set, and its rows on the pieces combine into a nonzero row over
$J_i^1$. This contradicts the chosen independence. Expanding a general
finite tensor in individual bases proves injectivity.
\end{proof}

\subsection{Higher derivatives on the pieces}
For several graph variables we will need two derivatives. On a compact
set with gaps, estimates for the gradient do not by themselves control
the Taylor remainder in the values.

\begin{lemma}[Higher regularity]\label{lem:higher}
In Lemma~\ref{lem:implicit}, if the coefficients and $X_i$ are
$C^{p,\theta}$ and the $f_i$ are $C^p$, $p=1,2$, then the $f_i$ have
individual $C^{p,\theta}$ representatives on pieces. In particular,
for $p=1$, $\theta=1$ they have $C^2$ representatives on pieces.
\end{lemma}

\begin{proof}
Induct on $p$ starting with Lemma~\ref{lem:implicit}. Differentiate
\eqref{eq:system} at density points. The unknowns $D f_i$ occur as
$B_i(D f_i)\dd X_i$. The coefficients and right side are
$C^{p-1,\theta}$ and the rank condition persists because each
$\dd X_i$ has a right inverse. Induction gives $C^{p-1,\theta}$
representatives of $D f_i$. On further pieces their jets through
order $p-1$ agree with those of $D f_i$ by repeated differentiation
at density points. Thus, with $P_{i,x}$ the degree $p$ Taylor polynomial
of $f_i$ at $x$, on localized compact marginals we have
\begin{equation}\label{eq:jets}
 |D^j(f_i-P_{i,x})(x')|\le C|x'-x|^{p+\theta-j},\qquad 1\le j\le p .
\end{equation}
The missing estimate is $j=0$. Controlling the derivative on a
disconnected set alone would not give it.

Choose the uniform sections and compact marginals as in the preceding
proof, requiring also that all phase derivatives of the equation
through order $p$ vanish at the retained points, as holds almost
everywhere by density. Now define $\omega(r)$ using
$|f_i(x')-P_{i,x}(x')|$ in place of the first difference.
If $\omega(r)/r^{p+\theta}$ is unbounded, maximize
\[
        \frac{\omega(t)}{t^p\max(t,\epsilon)^\theta}\qquad(t>0).
\]
The quotient tends to zero at $t=0$ for fixed $\epsilon$ since the
functions are $C^p$. At the maximizing scales $r\downarrow0$ we have
$r^{p+\theta}=o(\omega(r))$ and
\[
 \frac{\omega(t)}{\omega(r)}\le
 \begin{cases}(t/r)^p&t\le r,\\(t/r)^{p+\theta}&t\ge r.\end{cases}
\]

We claim that~\eqref{eq:weak} still tends weakly star to zero when
the subtracted value is replaced by $P_{i,z}(z+rh)$. On each line
use Hermite interpolation of degree at most $2p+1$ on the gaps,
matching the endpoint jets through $p$, and Taylor polynomials on the
exterior rays. On a gap of length $l$ the differences from the left
endpoint polynomial in derivatives of order $0\le j\le p+1$ are
bounded by
\[
           C l^{-j}\big(\omega(l)+l^{p+\theta}\big).
\]
This follows by scaling to the unit interval and using~\eqref{eq:jets}
at the opposite endpoint. These polynomials give a $C^p$ extension
on the line. The differences in order $j\le p$ are $o(l^{p-j})$
on shrinking gaps. More explicitly, subtract the original $C^p$
function on the line. The difference vanishes with its jets on the
slice, its $p$th derivative on shrinking gaps tends uniformly to zero,
and integration from the nearer endpoint gives the lower derivatives.

All Taylor errors of the extension for steps of length at most
$|h|r$ in orders $0\le j\le p$ are bounded by
$C_h\omega(r)r^{-j}$. On a gap of length $l\ge r$ use the bound on
the $(p+1)$st derivative and $\theta\le1$. On shorter gaps use the
displayed estimates for $j\le p$ at both ends of the step and the
small-scale bound on $\omega(l)$. Between slice points use
\eqref{eq:jets} and the definition of $\omega$. A step crossing gaps
splits at the first and last slice points. Translating the three jet
differences over distances $O_h(r)$ preserves the bounds.
Against a smooth test the full Taylor remainder integrates to
$O_h(r^{p+1})$ by translation and integration by parts. On each fixed
gap it is pointwise $O(r^{p+1})$ at interior points. The dominated
convergence argument of Lemma~\ref{lem:gaps} proves the claim.

Use the same comparison as in~\eqref{eq:compare}, now subtracting
the Taylor polynomial at $Z(x,y)$ in each normalized difference.
Indeed replacing each $f_j$ by that polynomial leaves the $p$-jet of
the equation at $(x,y)$ unchanged, hence zero. The resulting expression
is $O(r^{p+\theta})$ at both test points by the coefficient and chart
bounds. Restoring the remainders gives the frozen linear terms with
error $O((r+\omega(r))\omega(r))$. Thus the new left member of
\eqref{eq:compare} is $G_x(f_i(x')-P_{i,x}(x'))/\omega(r)$ at a
maximizing pair. The tests on the right are unchanged. The same
contradiction proves~\eqref{eq:jets} also for $j=0$.

These are the Whitney extension estimates for $C^{p,\theta}$
(see~\cite{Wh,Stein} and, for $C^{1,1}$,~\cite{LG}). For $C^{1,1}$
apply Rademacher to the gradient of the extension. Its differential
is symmetric almost everywhere by equality of distributional mixed
partials. At these points the second Taylor expansion follows by
integrating the gradient on segments. Lusin and Egorov give compact
pieces with continuous second jets and uniform little-oh remainders
for both values and gradients. Whitney extension gives $C^2$ there.
\end{proof}

Theorem~\ref{thm:products} also holds with $F_1,J_i^1$ replaced by
piecewise $C^2$ fields if the $X_i$ are $C^2$, keeping $L_i^0$
unchanged. Indeed, after obtaining $C^1$ graph matrices, apply
Lemma~\ref{lem:higher} with $p=1$, $\theta=1$ to the same system
on each piece. Its values, and hence its rank tests, are unchanged.

\begin{corollary}[Linear regularity]\label{lem:transverse}
Suppose $B_i,g,X_i$ are $C^2$ and
\begin{equation}\label{eq:trans}
             \sum_i B_i(s) f_i(X_i(s))=g(s)\qquad(s\in E)
\end{equation}
with $f_i$ individual $C^1$ vectors. On pieces each $f_i$ can be
replaced by an individual $C^2$ vector preserving every product.
More precisely there are full row rank matrices $H_i(x)$ of fixed
sampled rows of $B_i(x,y)$ spanning its rows on the piece, with
$H_i f_i$ individually $C^2$ there. For $C^{2,\alpha}$ data $B_i,g,X_i$,
$0<\alpha<1$, the representatives may be taken $C^{2,\alpha}$.
\end{corollary}

\begin{proof}
Minimize over positive restrictions the sum of the essential suprema
of the section row ranks of the $B_i$. By the rank observation these
ranks $r_i$ are attained on every positive part of almost every
non-null section. Remove the null sets of points with rows outside
the essential spans. For almost every marginal point, tuples of $r_i$
samples attaining that span have positive product measure, by successive
sampling and padding. Integrate the product of these sample measures
over phase points. Fubini gives fixed tuples for all sites at once
on a positive subset. Choose fixed independent rows to form $H_i$
and localize at their minors. Drop zero ranks. With
$R_i=H_i\trans(H_iH_i\trans)^{-1}$ replace $B_i,f_i$ by
$B_iR_i,H_if_i$. The products agree and the new matrices
satisfy~\eqref{eq:hered}.

For $C^2$ data use Lemma~\ref{lem:higher} with $p=1$, $\theta=1$.
For $C^{2,\alpha}$ data first make these replacements, then apply it
with $p=2$, $\theta=\alpha$ on the resulting pieces. Multiplying the
representatives by $R_i$ restores the original products.
\end{proof}

\section{A planar prefix with continuous curvature}\label{sec:plane}

Suppose $m=1$. There is now only one direction of differentiation
at each site. This allows us to adjoin the whole field of continuous
individual functions at that site and give its transcendence basis
arbitrary new derivatives. The point of Theorem~\ref{thm:products}
is that these choices can be made simultaneously, even when the
differential of a ray depends on several curvatures.

\begin{proof}[Proof of Proposition~\ref{prop:prefix} for $m=1$]
Write $J_i=J_i^1$ and $L_i=L_i^0$ as in Theorem~\ref{thm:products}
for $i\in\mathcal I$. On $J_i$ ordinary individual differentiation
is a well-defined derivation $\partial_i:J_i\to L_i$. Indeed agreement
on pieces implies agreement of phase differentials there, and
$\dd X_i$ has rank one. Let
\[
 H_0=c(s,J_i:i\in\mathcal I),\qquad
 H=\{f\in F:f\text{ is algebraic over }H_0\},\qquad
 M=H(L_i:i\in\mathcal I).
\]
Here $F$ consists of piecewise $C^1$ phase functions. We have $D\subset H$
by the prefix assumption. We first show
\begin{equation}\label{eq:planeinc}
                  T\subset M,\qquad \dd H\subset M^2 .
\end{equation}
For a ray $O+\tau v$ with contact normal $n$ the intersection rule is
\begin{equation}\label{eq:hit}
 \dd\tau=-\frac{n\cdot(\dd O+\tau\,\dd v)}{n\cdot v}.
\end{equation}
The parameter $\tau$ is rational in the ray and the contact.
Starting at $s$, the position differential therefore uses earlier
second data and current first data. At a selected site the second
derivative of the height is in $L_i$. At an unselected site
differentiate the slope's separable minimal equation over the
preceding first data and solve
$\dd z_{i,1}=z_{i,2}\dd X_i$ on a nonzero component. This recovers
its second derivative in $M$. Reflection now gives the next ray
differential. Thus $T\subset M$ and $\dd H_0\subset M^2$ by the
individual chain rule. Separability gives~\eqref{eq:planeinc}.

\smallskip\noindent\emph{Which measured entries are retained?}
Theorem~\ref{thm:products} implies that multiplication
$F\otimes_H M\to L$ is injective. Indeed the tensor algebra of the
individual extensions over $H$ embeds, remains embedded after scalar
extension to $F$, and has fraction field $M$. Localize at its nonzero
elements. Consequently every element of $F$ algebraic over $M$ is
already in $H$, since a list of powers independent over $H$ stays
independent over $M$. This includes the entire additional list of
the proposition. In particular an algebraic intersection found using
curvatures can be differentiated in $H$ without taking any measured
derivative of a curvature.

\smallskip\noindent\emph{The two derivations.}
For each $i$ choose a transcendence basis $U_i$ of $L_i/J_i$.
Their union, with site labels, is algebraically independent over $H$
by Theorem~\ref{thm:products}. For each $u\in U_i$ adjoin a tower
of jointly independent variables $u^{(1)},u^{(2)},\ldots$ over $M$,
and call the resulting ordered rational extension $M^*$.
An order extending the measured order exists, for example by
well-ordering the variables and adjoining each as positive infinite
over the field so far.

Extend $\partial_i$ by $u\mapsto u^{(1)}$, then uniquely across
$L_i/J_i(U_i)$ by separability, and shift the tower at that site.
More explicitly, the initial derivation on $J_i(U_i)$ takes values
in $L_i(u^{(1)}:u\in U_i)$, which contains the algebraic extension
being differentiated. On $H$ prescribe measured phase differentiation,
and on the extended individual fields prescribe
\begin{equation}\label{eq:planed}
              \delta_t f=(\partial_{s_t}X_i)\partial_i f,\quad t=1,2 .
\end{equation}
The rules agree on $J_i$. The tensor injection, Leibniz rule on
products and quotient rule therefore give derivations on $M^*$.
In particular all rules on $H$ give exactly the measured values.

\smallskip\noindent\emph{Commutation without second phase derivatives.}
Let $C=[\delta_1,\delta_2]$. It kills $c$ and $s$.
On each extended individual field~\eqref{eq:planed} gives
$Cf=(CX_i)\partial_i f$ by cancellation of the two second derivatives.
Induct along the word. At an unselected mark $C$ kills the first data
by separability over the preceding ones. At a selected mark write
$P=O+\tau v$ using the incoming ray. Since $C$ kills $O,v$ by induction,
$CP$ is parallel to $v$. The vector $CP$ is also tangent to the graph by
$Cz_{i,0}=z_{i,1}CX_i$. Transversality forces $CP=0$, hence $CX_i=0$.
Thus $C$ kills the extended individual field and the outgoing ray.
This proves commutation on all generators, including $H$ by separability.

\smallskip\noindent\emph{Constants.}
A common constant cannot use a tower variable. For a highest one
from any fixed tower, its successor occurs in a phase derivative
with coefficient the rational partial derivative times the corresponding
entry of $\dd X_i$. Some entry is nonzero, and derivatives of $M$
use at most first tower variables. Hence a constant $f$ lies in $M$.
In $\delta_t f$ the coefficient of $u^{(1)}$ for $u\in U_i$ is
\[
           (\partial_{s_t}X_i)\frac{\partial f}{\partial u},
\]
where the partial fixing $H$ and the other basis elements extends
uniquely over the algebraic extension. This follows on the basis and
$H$, then on $M$ by implicit differentiation. Thus all those partials
of $f$ vanish. In characteristic zero $f$ is algebraic over $H$.
Indeed, differentiate its monic minimal polynomial over the rational basis
field to see that all coefficients lie in $H$. A measured germ
algebraic over $H$ has piecewise $C^1$ representatives by a simple
root equation and a countable implicit-function cover. Hence $f\in H$
and its measured differential vanishes, giving $f\in c$. The reverse
inclusion holds by construction.
\end{proof}

\section{Separating the coefficients of a prefix}\label{sec:separate}

Assume $m\ge2$ throughout Sections~\ref{sec:separate}--\ref{sec:assembly}. Fix a prefix of
length $p$ for which~\eqref{eq:triangular} holds, and let $\mathcal I$
be the set of selected occurrences in it. Unless otherwise specified,
indices of individual fields in this section range over $\mathcal I$.

\subsection{Independent errors in differentiation}
Write $J_i^0\subset F$ and $L_i\subset L$ for the fields of piecewise
individual functions of $X_i$ of classes $\Freg$ and $\Lreg$,
respectively. The partition can be a partition in \emph{phase} space.
Individual derivatives are well defined on restrictions. If two such
representatives agree, their phase differentials agree a.e., and
$\dd X_i$ has full row rank. Choose representatives $e_{i\lambda}\in L_i$
of a basis of the vector space $L_i/J_i^0$ over $J_i^0$.

\begin{lemma}\label{lem:errors}
The classes of all $e_{i\lambda}$, for all selected sites together,
are linearly independent in $L/F$ over $F$.
\end{lemma}

\begin{proof}
For each site the entries $1,e_{i\lambda}$ are independent over
$J_i^0$. Apply the $C^2$ form of Theorem~\ref{thm:products} just
before Corollary~\ref{lem:transverse} on the pair charts supplied by
\eqref{eq:select}. Their products, including $1$ and those with just
one nonconstant factor, are independent over $F$.
\end{proof}

Put $J_i=cJ_i^0$ inside $F$. For $f\in J_i$ write
\begin{equation}\label{eq:split}
 \dd f=\sum_{a=1}^m\left(D_{ia}f+\sum_\lambda e_{i\lambda}
                                 U_{ia\lambda}f\right)\dd X_{ia} .
\end{equation}
All coefficients are in $J_i$ and the sums are finite for each $f$.
For $J_i^0$ expand the individual derivatives in the basis modulo $J_i^0$,
then use the chain rule and $\dd c=0$. Lemma~\ref{lem:errors} and the
rank of $\dd X_i$ give uniqueness, so $D_{ia}$ and $U_{ia\lambda}$ are
well-defined $c$-derivations. We do \emph{not} assume that the $D_{ia}$
commute on $J_i$. The entries $z_{i,\beta}$ through order $N$ belong
to $J_i^0$ since $k=N+2$. Through order $N-1$ their $D_{ia}$
derivatives are $z_{i,\beta+e_a}$ and all $U$ terms vanish. At order
$N$ the actual derivatives still exist in $L_i$. We use them for
substitution and, in two variables, to test the last layer.

\subsection{The field of second data}
Recall $D=D_p$ and
\[
 T=D(z_{j,\beta}:1\le j\le p,\ |\beta|=2).
\]
Every intermediate unoriented ray belongs to $D$, since a point on it
and a representative direction are obtained rationally by~\eqref{eq:reflect}
and the fixed coordinate changes. We use phase partials indexed by
$t=1,\ldots,2m$.

\begin{lemma}\label{lem:low}
All $\dd X_j$ in the prefix have entries in $T$, and $T$ is algebraic
over $D$ with the selected second derivatives adjoined. Every phase
partial of an element of $T$ lies in
\begin{equation}\label{eq:lowspan}
       \Span_T\bigl(1, z_{i,\beta}: i\in\mathcal I,\ |\beta|=3\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Process the hits in order. For a ray $O+\tau v$ meeting a graph at $P$
with normal $n$, solve
\[
 \dd P=\dd O+v\,\dd\tau+\tau\,\dd v,\qquad
 \dd\tau=-\frac{n\cdot(\dd O+\tau\,\dd v)}{n\cdot v}.
\]
The scalar $\tau$ is rational in the ray and $P$, and the denominator
is nonzero. Differentiating the reflected direction uses the change of
the normal and hence only second data at this hit. Thus the current
position differential uses only preceding second data and current first
data. The first differentials of $D_{j-1}$ use only the data through
order two at the preceding hits.

At an unselected $j$, differentiate a separable minimal equation over
$D_{j-1}$ for each slope by~\eqref{eq:triangular}. The resulting slope
differential is known over $D_j$ with the preceding second data. It is
the Hessian times $\dd X_j$. Invert a full minor to obtain the Hessian.
Induction gives the algebraicity assertion. Finally $\dd D$ has entries
in $T$, and differentiating a selected second entry uses its third
entries linearly, with coefficients in $T$. The quotient rule and
separability for the algebraic extension preserve this linear span.
\end{proof}

\subsection{Individual coefficient fields}
Form the subfields of $F$
\[
 H=T(J_i:i\in\mathcal I),\qquad G_i=T(J_j:j\in\mathcal I,\ j\ne i).
\]
By~\eqref{eq:split} and Lemma~\ref{lem:low} the actual phase partial
of every $f\in H$ has a unique expansion
\begin{equation}\label{eq:nabla}
  \partial_{s_t} f=\nabla_t f+\sum_{i,\lambda} e_{i\lambda}
                                         V_{ti\lambda}f
\end{equation}
with coefficients in $H$. Existence follows on generators and by the
quotient rule, uniqueness by Lemma~\ref{lem:errors}. All coefficient
operators are derivations. In particular $V_{ti\lambda}$ kills $G_i$.
On $J_i$ it is $\sum_a (\partial_{s_t}X_{ia})U_{ia\lambda}$. Also
\begin{equation}\label{eq:other}
       \nabla_t G_i\subset \Span_{G_i}(1,z_{i,\beta}:|\beta|=3).
\end{equation}
Indeed the other sites' third entries already lie in $G_i$, and the
quotient rule for its elements divides only by elements of $G_i$.

Choose $b_\nu\in G_i$, including $1$, forming a $J_i$-basis of the
$J_i$-linear span of $G_i$ in $H$. Let $A_i\subset J_i$ be the field
over $c$ generated by all coefficients $a_\nu$ in the finite expansions
\begin{equation}\label{eq:expansion}
                   g=\sum_\nu a_\nu b_\nu,\qquad g\in G_i .
\end{equation}
It contains $J_i\cap G_i$, in particular $X_i$ and the graph entries
through order two. We do not require $A_i\subset G_i$.

\begin{proposition}[Coefficient separation]\label{prop:separation}
For all $a,\lambda$ one has
\begin{equation}\label{eq:coeff}
 U_{ia\lambda}A_i=0,\qquad
 D_{ia}A_i\subset A_i(z_{i,\beta}:|\beta|=3).
\end{equation}
Put $T_0=T(A_i:i\in\mathcal I)$. For any fields $A_i\subset K_i\subset J_i$
the multiplication map
\begin{equation}\label{eq:joint}
        \bigotimes_{i\in\mathcal I}
                    (T_0\otimes_{A_i}K_i)\longrightarrow H
\end{equation}
is injective, where the outer tensor product is over $T_0$.
\end{proposition}

\begin{proof}
First $J_i$ and $A_iG_i$ are linearly disjoint over $A_i$. The
$A_i$-span of the $b_\nu$ contains $A_i$ and $G_i$ and is closed under multiplication by~\eqref{eq:expansion} for each product $b_\nu b_\mu$. Its fraction
field is $A_iG_i$. The $b_\nu$ remain independent over $J_i$, so the
tensor injection for the algebra persists upon localization.

Take a column $w$ of a right inverse over $T$ to $\dd X_i$, so that
$\dd X_i\,w=e_a$. Contract the phase operators with $w$ \emph{before}
comparing coefficients, since the entries of $w$ need not lie in $J_i$.
Applying $\sum_t w_t V_{ti\lambda}$ to~\eqref{eq:expansion} gives
$0=\sum_\nu (U_{ia\lambda}a_\nu)b_\nu$ because $g,b_\nu\in G_i$.
These coefficients therefore vanish. With $\nabla_w=\sum_t w_t\nabla_t$
the remaining comparison reads
\[
       \sum_\nu (D_{ia}a_\nu)b_\nu
            =\nabla_w g-\sum_\nu a_\nu\nabla_w b_\nu .
\]
Use~\eqref{eq:other} on the right and reexpand its $G_i$ factors by
\eqref{eq:expansion}. All coefficients now lie in the field on the
right of~\eqref{eq:coeff}, inside $J_i$. Compare in the $J_i$-basis
and use the derivation rules to obtain~\eqref{eq:coeff}.

Finally expand any finite tensor in products of elements of $A_i$-bases
of the $K_i$. In a relation over $T_0$, the coefficients of the basis
at one index, after collecting all other factors, belong to $A_iG_i$,
which contains $T_0$ and the other $K_j$. Linear disjointness makes
each such coefficient zero. Repeating at the other indices proves
\eqref{eq:joint}.
\end{proof}

\section{Prolongation of one scalar graph}\label{sec:prolong}

Fix $i\in\mathcal I$ and suppress $i$. Write $A=A_i$, $z_\beta=z_{i,\beta}$
and $\partial_a=D_{ia}$ on the fields
\[
                  K_l=A(z_\beta:|\beta|\le l),\qquad 2\le l\le N.
\]
By~\eqref{eq:coeff}, $\partial_a K_l\subset K_{l+1}$ for $2\le l<N$,
and these are actual graph-coordinate derivatives in the sense that
$\dd f=\sum_a\partial_a f\,\dd X_a$ there. They commute whenever two
steps are available. Indeed differentiate this last identity in phase
coordinates and skew the two indices. The second derivatives of $X_a$
cancel, and independence of the forms $\dd X_a$ gives symmetry of the
graph second derivatives. This uses only piecewise second differentiation
and hence also holds for $A$, even though $c$ may contain nonscalar germs.

\subsection{Choosing a layer of derivatives}

Order the multi-indices first by total degree and then lexicographically,
writing $\prec$ for this order. It is preserved by a common increment.
Since all entries of degree at most two are in $A$, classify indices
in the measured range $3\le |\beta|\le N$ and, when $m=2$, also
at order seven. For this last layer work in $L$. Its entries are
$C^1$ and need not yet be in $J_i^0$. An index is a \emph{leader} if $z_\beta$
is algebraic over the field generated by $A$ and all earlier entries.
Every successor of a leader within this range is a leader. Differentiate a
separable equation in phase coordinates, using that $A$ differentiates
in graph coordinates into $K_3$ and earlier indices shift to earlier
indices. Comparing coefficients of the independent forms $\dd X_a$
uses actual derivatives, including the step from order six to seven. The nonleaders are
algebraically independent over $A$, by taking the last index in a
relation.

The construction is related to principal realizations of differential
kernels. Compare Gustavson and Le\'on S\'anchez~\cite[Theorems~14, 18 and
Proposition~20]{GL}, in particular their two-variable counting
argument. Here $A$ need not be a differential field under the given
operators. We also need a free successor at every new free index and
specialization of the first new layer. We give the details.

For a cutoff $h\ge4$ in this range let
\begin{equation}\label{eq:gap}
 \mathcal D=\bigcup_{\mu}(\mu+\N^m),
\end{equation}
using the componentwise minimal leaders through $h$. Up to degree $h$
this is exactly the set of leaders. Call indices outside these cones
above $h$ free. We choose $h$ as follows.

\smallskip\noindent\emph{At least three variables.}
Some band $(s_j,s_{j+1}]$, $0\le j\le b$, contains no new minimal
leader. Otherwise one from each band gives a sequence of length $b+1$
in the tree. Set $h=s_{j+1}$ and $u=s_j$. Every $|\mu|\le u$,
$|\mu\vee\nu|\le2u\le h$ for any two minimal leaders, where $\vee$
denotes componentwise maximum, and $h\ge mu$.

\smallskip\noindent\emph{Two variables.}
Identify degree $l$ with $\{0,\ldots,l\}$ by the first coordinate,
and let $S_l$ be its set of leaders. Then
$S_{l+1}\supseteq S_l\cup(S_l+1)$. If $|S_4|\le1$, take $h=4$.
Otherwise look for the first $h\in\{4,5,6\}$ with
$|S_{h+1}|=|S_h|+1$. The size of $S_l\cup(S_l+1)$ equals $|S_l|$
plus the number of consecutive blocks of $S_l$. Hence at such a
stop $S_h$ is one interval $[a,b']$ of integers and
$S_{h+1}=[a,b'+1]$. All free indices at $h+1$ are then measured
nonleaders.

If there is no such stop, three increases by at least two give
$|S_7|\ge 2+3\cdot2=8$. Thus the entire seventh layer consists of
leaders. Take $h=7$. This last possibility costs no extra regularity.
Indeed set $K_7=K_6(z_\beta:|\beta|=7)$. It is algebraic over
$K_6\subset F$, so every seventh entry
is piecewise $C^2$ in phase by a separable equation and the implicit
function theorem. It is then piecewise $C^2$ individually as well.
On any positive piece in $(X_i,y)$ coordinates where the phase and
individual representatives agree, freeze $y$ by Fubini to get a
$C^2$ function on a positive set of marginal points with non-null
sections. Restrict to those sections and repeat by the countable
cover argument of Section~\ref{sec:transverse}. This puts $K_7$ in
$J_i$ and each seventh entry in $J_i^0$. Thus the shifts from degree
six are actual $D_{ia}$ derivatives with zero $U$ terms. In this case
$\partial_a K_6\subset K_7$, so $\partial_a K_7\subset K_7$ by
separability. Its values are measured derivatives by the same minimal
equations. In particular they agree on seventh entries with the
measured eighth entries. No eighth derivative needs to be differentiated.

For every nonempty chosen $S_h$, including a singleton or the full
seventh layer, the degree $h+t$ part of $\mathcal D$ is $[a,b'+t]$.

In either construction every free $\beta$ has a free successor. For
$m\ge3$ increase a coordinate already greater than $u$, which exists
since $|\beta|>h\ge mu$. No minimal leader can first be dominated
in this step. For $m=2$ keep the first coordinate fixed to the left
of the interval and increase it to the right. Empty cones impose
no restriction.

Reserve $z_\beta$ for measured entries, including those of degree
$|\beta|=h+1\le k(d)$. Write $Z_\beta$ for the entries of the prolongation,
with $Z_\beta=z_\beta$ for $|\beta|\le h$. Above $h$ an index outside
$\mathcal D$ is free in the prolongation even if it is a measured leader.

\begin{lemma}[Scalar prolongation]\label{lem:prolong}
Retain $K_h$ and adjoin algebraically independent indeterminates $Z_\beta$
for $|\beta|>h$, $\beta\notin\mathcal D$. On this rational function
field there are commuting derivations extending the prescribed ones on
$K_{h-1}$, with $\partial_a Z_\beta=Z_{\beta+e_a}$ for every $\beta$.
The new entries in $\mathcal D$ are rational in lower and earlier entries.
In the first new layer, substituting $Z_\beta\mapsto z_\beta$ for
$|\beta|=h+1$, $\beta\notin\mathcal D$, recovers all measured first
derivatives of $K_h$.
\end{lemma}

\begin{proof}
Write $\widehat K_l=A(Z_\beta:|\beta|\le l)$, so $\widehat K_l=K_l$
through degree $h$. Suppose the entries through $l\ge h$ are present
and the derivations are defined from $\widehat K_{l-1}$ into
$\widehat K_l$, with commutation through $\widehat K_{l-2}$. Process
indices $\gamma$ of degree $l+1$ in order. A predecessor $\beta=\gamma-e_a$
in $\mathcal D$ forces a candidate for $Z_\gamma$ by differentiation of a
separable equation of $Z_\beta$ over the earlier field. More explicitly,
for $p(Z_\beta)=0$ the value is
\[
                 -\frac{(\partial_a p)(Z_\beta)}{p'(Z_\beta)},
\]
with $\partial_a$ on the coefficients. This requires only shifts of
earlier entries and the known derivatives on $A$. The separant belongs
to $\widehat K_l$ and is nonzero. When $l>h$ the entry being differentiated
is already rational over earlier entries. For each fixed $a$, the required
partial extension is made in the order of the predecessors, since their
$a$-shifts respect the order. An image can be prescribed arbitrarily at
a transcendental predecessor and is uniquely determined at an algebraic
one. Thus the only question is equality of the forced candidates for
the same $\gamma$.

\medskip\noindent\textit{Step A. A common predecessor.}
Suppose $a\ne b$ and $\alpha=\gamma-e_a-e_b\in\mathcal D$ (here
$\alpha$ is a multi-index). Write $F_{\le\delta}$ and $F_{<\delta}$
for the fields over $A$ generated by entries up to and strictly before
$\delta$ in the orderly ranking, and put
\[
 L_{l+1,<\gamma}=\widehat K_l(Z_\eta:|\eta|=l+1,\ \eta\prec\gamma).
\]
At this stage the partial extensions of $\partial_a$ and $\partial_b$
are defined on $F_{<\gamma-e_a}$ and $F_{<\gamma-e_b}$, respectively.
Extend each to include its forcing predecessor by the unique separable
rule just given, with values still in $L_{l+1,<\gamma}$. Since
\begin{equation}\label{eq:domains}
 \partial_b(F_{\le\alpha})\subset F_{\le\gamma-e_a},\qquad
 \partial_a(F_{\le\alpha})\subset F_{\le\gamma-e_b},
\end{equation}
the difference
\[
 \partial_a\partial_b-\partial_b\partial_a:
             F_{\le\alpha}\longrightarrow L_{l+1,<\gamma}
\]
is a derivation since the two cross terms cancel in the
product rule. The inclusions follow by shifting the ranks and using
$\partial A\subset K_3$. The derivation vanishes on $F_{<\alpha}$. Indeed it vanishes on $A$ by the measured commutation, and the mixed shifts
of earlier entries precede $\gamma$ and are already consistent. It thus
vanishes on the algebraic entry $Z_\alpha$ by separability. Its two
mixed derivatives are exactly the candidates to be compared.

\medskip\noindent\textit{Step B. Connecting two predecessors.}
For $m=2$ and $|\gamma|=h+t$, $t\ge2$, use the interval
$[a,b']$ of the cutoff construction. Two forcing predecessors
require $a+1\le\gamma_1\le b'+t-1$. Thus
$\gamma-e_1-e_2\in\mathcal D$ and Step A applies.
At $t=1$ two forcing predecessors are impossible when $|S_4|\le1$
and $h=4$ was chosen for that reason. In the other case all free
entries of degree $h+1$ are algebraically independent over $K_h$
in the measured data. Each is a nonleader at a stop before seven,
and there are no such entries at a full seventh layer. The candidate
formulas in this layer agree upon substitution of the measured entries,
by measured differentiation in ranking order. Independence therefore
makes them identical in the free variables. For example, consecutive leaders $(2,2),(3,1)$
can both force $(3,2)$ even when $(2,1)$ is not a leader. This is
why the first layer requires its own check.

For $m\ge3$ and forcing predecessors $\gamma-e_a,\gamma-e_b$, choose
minimal leaders $\mu,\nu$ below them, respectively. Since
$|\mu\vee\nu|\le h<|\gamma|$, there is an axis $c'$ with
$\gamma_{c'}>(\mu\vee\nu)_{c'}$. The predecessor $\gamma-e_{c'}$
is forcing. If $c'\ne a$, then $\gamma-e_{c'}-e_a\ge_{\rm cw}\mu$,
so Step A compares it with $\gamma-e_a$. If $c'=a$ there is nothing
to compare. The same argument with $b,\nu$ completes the comparison.

Every $\gamma\in\mathcal D$ in this layer has a forcing predecessor,
since it lies strictly above a minimal leader. Use its forced value.
Outside the cones use the new independent variable. Nonforcing
predecessors take the assigned image. The resulting derivations on
$\widehat K_l$ commute on $\widehat K_{l-1}$ by the common shifts on
generators and commutation on $A$. Induction and union give the desired
derivations.
For $l=h$ the same differentiations hold for the measured entries through
$h+1\le k(d)$ and the only required divisions are by nonzero elements
of $K_h$. Thus the first derivatives of $K_h$ are polynomials over $K_h$
in the free $Z_\beta$ of degree $h+1$. Substituting the corresponding
$z_\beta$ recovers the measured derivatives, even though these measured
entries need not be algebraically independent over $K_h$. This substitution
is made in the polynomial formulas, not on the whole rational function field.
\end{proof}

\section{A differential field for the prefix}\label{sec:assembly}
Restore the site indices. Let $h_i,\mathcal D_i$ be the choices
in~\eqref{eq:gap}. They need not agree across sites. Form the measured
field and its rational extension
\begin{equation}\label{eq:assembly}
 \begin{split}
 R&=T_0(K_{i,h_i}:i\in\mathcal I)\subset F,\\
 R^*&=R(Z_{i,\beta}:i\in\mathcal I,\ |\beta|>h_i,\;
                                      \beta\notin\mathcal D_i).
 \end{split}
\end{equation}
All new variables are jointly independent over $R$. The extension can
be ordered extending the measured order, for example by ordering
successive indeterminates as positive infinite elements over each
preceding field.
\begin{proof}[Proof of Proposition~\ref{prop:prefix} for $m\ge2$]
\textit{Assembly.}
On $T_0$ use measured differentiation. Its values are in $R$ by
Lemma~\ref{lem:low} and~\eqref{eq:coeff}. On the prolonged field of
site $i$ prescribe
\begin{equation}\label{eq:phase}
          \delta_t f=\sum_a (\partial_{s_t}X_{ia})\partial_{ia} f,
\end{equation}
where $\partial_{ia}$ are the commuting graph derivations of
Lemma~\ref{lem:prolong}. The coefficients are measured entries of $T$.
These rules agree on $A_i$ by~\eqref{eq:split} and~\eqref{eq:coeff}.
They therefore define derivations on the tensor product in
\eqref{eq:joint} with $K_i=K_{i,h_i}$, taking values in $R^*$: apply
the Leibniz rule on simple products, with agreement on the identified
scalars. Injectivity and localization give the derivations on $R$ with
values in $R^*$. The new variables are independent, so~\eqref{eq:phase}
extends the prescriptions to $R^*$.

On $T$ and the $A_i$ the first two phase derivatives are the measured
ones. The first derivatives involve at most order three and the next
ones at most order four, within the range of agreement at every site.
Thus they commute there. On each prolonged individual field, expanding
the commutator in~\eqref{eq:phase} gives the graph commutators and
\[
      \sum_a (\delta_t\delta_r X_{ia}-\delta_r\delta_t X_{ia})
                                                        \partial_{ia}f .
\]
Both vanish, the latter since $X_i\in T$. The phase derivations therefore
commute on the whole field. In particular the tangent, incidence and
reflection equations of the prefix hold with their recorded first
differentials. This construction does not assert that the higher
formal entries are derivatives of the walls.

\medskip\noindent\textit{Constants.}
Each new free index at any site has a free successor by the construction
in Section~\ref{sec:prolong}.

If a common constant $f\in R^*$ depends on a new variable at $i$, take
the largest such index $\beta$ in the orderly ranking on which it
genuinely depends as a rational function. Choose a free successor $\beta+e_a$ and a
column $w$ over $T$ with $\dd X_i\,w=e_a$. The derivation
$\sum_t w_t\delta_t$ induces $\partial_{ia}$ on the individual field.
In its value on $f$ the coefficient of the fresh indeterminate
$Z_{i,\beta+e_a}$ is precisely the nonzero rational partial derivative
of $f$ in $Z_{i,\beta}$. Indeed smaller indices shift earlier, and any
forced shift uses only earlier entries. Derivatives of $K_{i,h_i}$ use
at most the first new layer, strictly below this successor. Derivatives
of $T_0$ lie in $R$, and the remaining individual factors introduce no
new variable of site $i$, since the phase coefficients lie in $T$.
Independence of the fresh variable makes the differentiated equation
impossible. Thus a constant lies in $R$.

For $f\in R$, each derivative can be written using the first new
layers only, polynomially in their free variables with denominators
from $R$. To see this, differentiate a rational presentation of $f$ and use the
first-layer formulas of Lemma~\ref{lem:prolong}. If the derivative
vanishes, substitute $Z_{i,\beta}\mapsto z_{i,\beta}$ in these layers
at all sites. This gives zero for the measured derivative of $f$. Hence
$f\in c$, and conversely $c$ is killed by construction.

\medskip\noindent\textit{Finite extensions.}
For a finite list in $F$ algebraic over $T$, first adjoin it to $R$
inside $F$ and then restore the same independent variables. This gives
an ordered algebraic extension of $R^*$, using an order on the rational
extensions compatible with the enlarged measured base. By separability
the derivations extend uniquely, and their commutators remain zero.
For a constant in the extension, differentiating its monic minimal
polynomial over $R^*$ gives a polynomial of lower degree vanishing at
that constant. All coefficients of the minimal polynomial thus belong
to $c$. Real closedness of $c$ precludes any new real algebraic
constant~\cite[Theorem~2.11]{BPR}. Finally, differentiate the added
entries' separable minimal equations over $T$. Agreement on $T$ forces
agreement of their first derivatives with the measured ones.
\end{proof}

\section{Real Taylor models and their constants}\label{sec:taylor}

Let $\mathcal E$ denote the ordered differential field just obtained,
as in Proposition~\ref{prop:prefix} in either dimension range.
We want real series for finitely many entries and all their derivatives.
We cannot assume that the entire field $c$ embeds in $\R$.

\begin{lemma}[Injective Taylor model]\label{lem:taylor}
Let $K\subset\mathcal E$ be the differential field generated over $\Q$
by finitely many entries, including $s$. Given finitely many strict
sign tests on nonzero elements of $K$, there is a field embedding
$\varphi:K\to\R$ preserving those signs. The map
\begin{equation}\label{eq:taylor}
 \mathcal T f=\sum_{\beta\in\N^{2m}}\varphi(\delta^\beta f)
                          \frac{\xi^\beta}{\beta!}
          \quad (f\in K)
\end{equation}
is an injective differential homomorphism into $\R[[\xi_1,\ldots,\xi_{2m}]]$,
where the derivations on the target are the coordinate partials.
Moreover $\mathcal T s=\varphi(s)+\xi$.
\end{lemma}

\begin{proof}
We use the polynomial localization in the proof of the real specialization
lemma~\cite[Lemma A.2, \S A.2]{PW}. Its statement alone only requires
a homomorphism, not injectivity. We include the argument and the extra
choice giving injection.

Write $g_1,\ldots,g_r$ for the generators and
$B=\Q[\delta^\beta g_i:i,\beta]$. Order the entries by
$(|\beta|,\beta,i)$ lexicographically. If an entry is algebraic over
the earlier field, choose a polynomial equation over the earlier ring
with nonzero separant $S$ at that entry. Applying any positive derivative
increment $\gamma$ to the equation gives $S\delta^{\beta+\gamma}g_i$
as a polynomial in strictly earlier entries than this shift. The only
terms attaining its rank put all derivatives on a single occurrence of
the entry. Thus the dependent indices for each $i$ are upward closed
and have finitely many minimal elements, by the subsequence argument of
Section~1. Choose equations only for those minimal entries. For an order
$b_0$ including them, their coefficients and separants, and numerators
and denominators of all sign tests, let $B_0$ be the ring through that
order localized at the product $S_*$ of the chosen separants (empty
product $1$). In increasing rank the differentiated equations give
\[
 B[1/S_*]=B_0[\text{independent entries of order greater than }b_0].
\]
This is a polynomial ring since the last independent entry in any proposed
relation would be algebraic over its predecessors.

The fraction field of $B_0$ is finite separable over $\Q(t_1,\ldots,t_l)$
for a finite transcendence basis $t$. Take a primitive element $\theta$.
Write the generators of $B_0$ and the tests rationally in $(t,\theta)$.
The minimal equation for $\theta$, nonvanishing of its separant and of
all required denominators, and the strict tests hold in a real closure
of $\mathcal E$~\cite[\S 2.1, p.~43]{BPR}. After clearing denominators,
we express the existence of a solution by a single finite existential
sentence over $\Q$. By Tarski's transfer principle for real closed
fields~\cite[Ch.~2, \S 2.5.1, Theorems~2.80--2.81]{BPR}, this sentence
holds in $\R$. Near such a solution the simple real root continues on an
open ball in the $t$ variables and the strict conditions persist. Choose
algebraically independent real $t$ there, avoiding countably many rational polynomial
zero sets. Irreducibility of the minimal polynomial is preserved by the
resulting rational function field isomorphism, so the chosen root gives
an embedding of $\Frac B_0$. For an empty basis simply use the real
root supplied by transfer. Send the remaining countably many independent
entries to algebraically independent reals over this countable image.
This embeds $K=\Frac B$ with the required signs.

The product rule and commutation prove~\eqref{eq:taylor} is a differential
homomorphism. Its constant coefficient is the injection $\varphi$.
In particular every nonzero denominator maps to a unit. The assertion
on $s$ follows from $\delta_t s_r=\mathbf1_{t=r}$.
\end{proof}

\begin{lemma}[Transfer of dependence]\label{lem:rank}
For finite tuples in $K$, transcendence degrees over $c$ in $\mathcal E$
agree with those of their Taylor images over $\R$ in the formal fraction
field. In particular, for finite tuples $u,v$ in $K$,
\[
   u\text{ is algebraic over }c(v)
   \quad\Longleftrightarrow\quad
   \mathcal T u\text{ is algebraic over }\R(\mathcal T v).
\]
\end{lemma}

\begin{proof}
Use the Taylor independence argument of~\cite[Lemma 1.4, \S 1.6]{PW}.
For $g_1,\ldots,g_r\in K$ let $M(g_1,\ldots,g_r)$ be the matrix with
rows $(\delta^\beta g_j)_j$ for all $\beta$, including zero. Then
\begin{equation}\label{eq:rank}
 \dim_c\Span_c(g_1,\ldots,g_r)=\rank_K M(g_1,\ldots,g_r).
\end{equation}
Indeed a $c$-relation gives a column relation over $\mathcal E$, hence
dependence over $K$ by the minors, even if the given coefficients do
not lie in $K$. Conversely normalize a minimal-support $K$-relation
between columns to have one coefficient $1$. Differentiate each row
and subtract the corresponding shifted row. The new relation loses the
normalized column, so minimality forces every differentiated coefficient
to vanish. The normalized coefficients lie in $K\cap c\subset c$.
Applying the two implications to sublists gives~\eqref{eq:rank}.

The matrix of the series is its image under $\mathcal T$, so all finite
minor tests are preserved. The constants of the real formal fraction
field are precisely $\R$, for instance by embedding it differentially
in an iterated Laurent series field and comparing exponents successively.
The same argument there gives the rank over real constants, and works
also with complex coefficients. Applying it to finite lists of monomials
detects algebraic independence of every subtuple, thus the transcendence
degree of every finite tuple. For each component $u_i$ use specifically
\[
                 \trdeg_c c(v,u_i)=\trdeg_c c(v).
\]
This equality is equivalent to relative algebraicity and is preserved
in both directions. It avoids transferring a putative polynomial
relation all of whose coefficients might vanish on $v$.
\end{proof}

\subsection{From differential entries to actual formal mirrors}\label{sec:realize}
Take the first data of each occurrence, the successive rays and all
other entries needed in an application among the finite generators.
Incidence, tangency, and the reflection laws are identities in
$\mathcal E$, so~\eqref{eq:taylor} makes them identities of series to
all orders. The axes and origins are rational. Choose the finitely many
strict signs needed at the center, including signs of flight lengths
when present. Nonzero minors of the position maps and transverse
pairings remain nonzero at the center by injectivity.

For each occurrence complete the $m$ series $X_a-X_a(0)$ to a formal
coordinate system by an invertible minor. In those coordinates
$\dd z_0=\sum_a z_{e_a}\dd X_a$ says that the height is independent of
the other $m$ variables and that the recorded slope is its gradient.
This produces an individual real formal graph at the specified contact.
Transversality and formal implicit uniqueness recover exactly the
recorded intersection on varying the incoming line. Thus the entries
give the full $2m$-parameter optical family, with independent choices
of germs at repeated visits, not just a collection of jets at a single
phase point. No closing hypothesis is needed for this step.

\section{Focal recovery in formal optics}\label{sec:focal}

We now work solely with the real formal families of
Section~\ref{sec:inputs}. The symbols $\jet_A$ and $E_W$ refer to the
\emph{full} formal fields of Definition~\ref{def:fields}, not measured
fields. In contrast, let
\[
       \Lambda(W)=\C(\text{all rays of }W,\ \first_P:P\text{ a mark of }W)
\]
use just first data and unoriented rays, including the bounding rays.
For a power it includes all constituent contacts. We work at the generic
center in the original formal fraction field. Thus a nonzero denominator
there suffices. Transported marks need not be evaluated at exceptional
points of the original real chart.

\begin{theorem}[First data at a focal contact]\label{thm:focal}
In a full real formal family let marks $A,B$ be separated by a word $I$
of transverse reflections. If their joint position differential has rank
less than $2m$, then the position and slope of $B$ are algebraic over
the real constants, the line after $A$, and the first data of $A$ and
the intervening contacts. The endpoint marks need not have distinct
mirror labels.
\end{theorem}

\subsection{The permitted word operations}\label{sec:operations}
Mirror labels here distinguish geometric germs. In a common graph
chart, coincident generic positions with identical full graph jets
represent the same marked germ, regardless of the names of the visits.
We record the precise parts of the formal theory we use. The operations
are those of~\cite[\S\S 2.2--2.3, 9.3, 9.6, 12.1, 13.4, 18.1]{PW}.
They have the following content.

\begin{itemize}
\item Move affine hyperplanes to a final fixed isometry, conjugating
later mirrors. The nonlinear letters are single nonquadrics, including
nonalgebraic marks, and nonzero powers of a single quadric. On the
ordered-point cover of a quadric an immediate return to the same
marked contact cancels, and the other choice continues the power.
A nonzero power counts as one letter. Its full field over a bounding
line is the quadratic intersection field. The actual ordered contacts
are retained.
\item Interchange adjacent \emph{distinct} labels only by the reversible
transports of~\cite[Proposition 2.3, \S\S 9.3, 9.6]{PW}: the symmetry
interchanges and the confocal quadric interchanges, including the conic
case of~\cite[\S 13.4]{PW}. For the symmetry criterion let $K$ be the
common coefficient field generated over $\C$ by the positions and jets
of two independent generic marks. Take all direction spaces and linear
spans in $K^d$. With $P$ supplying the flat $F_P$ of constant tangent
hyperplane and $n_Q$ a normal at the other mark $Q$, the criterion is
\[
                n_Q\in\operatorname{dir} F_P+\Span_K\{Q-P\},
\]
or the condition with the names exchanged. The coefficient of $Q-P$
may thus depend on both jets. Here $F_P$ is the affine flat through $P$
in the kernel directions of the shape operator at the generic point.
The cited results give rational, invertible transports
of marked choices and full jets, preserving regularity, labels, the
bounding ray map and action. In particular the original full field over
the bounding rays is unchanged. Across a fixed marked choice the
transport of the other choice is bijective. Powers are moved one
constituent at a time. Inverse transports preserve the distinction
between immediate reversal and continuation.
\item Cancel identical consecutive marks and merge adjacent powers
of the same quadric, dropping a zero power. A word is \emph{reduced}
if no sequence of allowed interchanges permits one of these reductions.
Whenever possible perform a reduction after finitely many interchanges.
The number of letters falls, so a reduced word is reached. Each interval
of every allowed ordering of a reduced word is reduced. No uniqueness
of a reduced representative is needed.
\end{itemize}

We will use the following two results from~\cite{PW}, with common
constants $\C$.

\begin{lemma}[Common ray, {\cite[Lemma 4.1, \S\S 3, 4.1]{PW}}]\label{lem:common}
Let two transverse marks on the same line have heights separately
transcendental over a differential field containing the line coordinates,
in a differential overfield with the same constants. Then either the
heights agree, or each remains transcendental after adjoining the
entire incidence of the other to that field.
\end{lemma}

\begin{theorem}[Reduced paths, {\cite[Theorem 18.1(1), \S 18.1]{PW}}]\label{thm:reduced}
At either end of a reduced path, a nonalgebraic end contact is free over
the full field of the remaining path on the shared line, with transcendental
position on that line. No closing condition is imposed.
\end{theorem}

This is assertion~1 only of the reduced-path theorem. In particular we
will not infer that an arbitrary dependence of two marks classifies a
ray map, nor assume that a word with the two endpoints added is reduced.

\subsection{First data under an interchange}\label{sec:transport}
We need an order observation beyond the full-field invariance. In a
symmetry interchange the mark supplying the flat moves along that flat
with its tangent hyperplane unchanged. Its new position is the intersection
of the new incident line with that \emph{hyperplane}, since the flat is
contained in it and the transported incidence is transverse. The other
position and its tangent hyperplane are taken by the affine tangent
reflection at the flat. These are precisely the transports of
\cite[Proposition 2.3 and \S 9.3]{PW}. Thus there is no need to compute
the kernel of the shape operator to find the new first data. This
observation computes the change once it is allowed. Testing the
symmetry hypothesis may still require higher derivatives.

For confocal interchanges the quadratic equations are over the constants.
Successive intersections are algebraic, the ordered choices are those
transported in~\cite[\S 9.6]{PW}, and the normals come from the quadratic
equations. This includes the planar case. Grouping or merging powers
uses the same ordered cover. Deletion and conjugation introduce no higher
jets. Consequently the first data after reduction are algebraic over
the old first data and rays. Under interchanges alone this holds in both
directions.

There is a stronger fact for an end interchange $A_0M\mapsto M'A'$ with
$A_0$ nonalgebraic. We must invert the transport of $A_0$ using the
\emph{original} choice $M$, not the transported choice $M'$. Such an
interchange is a symmetry interchange. Denote the original incident and
departing rays of the block $M$ by $L_{\rm in},L_{\rm out}$, so that
$A_0$ marks $L_{\rm in}$ and $A'$ marks $L_{\rm out}$. Write $H_P$
for the affine tangent hyperplane at a point $P$.

\begin{lemma}[Transport over the original block]\label{lem:transport}
The first data of $A_0$ and $A'$ are mutually rational over the original
first data and rays of $M$. This also holds when $M$ is an ordered
quadric power.
\end{lemma}

\begin{proof}
For a quadric power $M=Q^n$ put $r=|n|$. List the constituents in
traversal order, with the initial choice on the ordered-point cover
accounting for the sign of $n$. Since transport preserves both labels,
the same symmetry criterion applies at each crossing, with the same
label supplying the flats. Denote the original positions by $P_1,\ldots,P_r$
and the successive original rays by
$L_0=L_{\rm in},L_1,\ldots,L_r=L_{\rm out}$. The same formulas with
$r=1$ cover a single letter, including a nonquadric.

\medskip\noindent\textit{Case I. The crossed label supplies the flats.}
When $Q$ supplies the flats, the constituent at $P_j$ moves in its flat
with $H_{P_j}$ unchanged. The passing mark and its tangent hyperplane
are acted on by $R_{P_j}$. After this elementary interchange the passing
mark is on $L_j$ since the ray leaving the pair is unchanged. Thus the
intermediate rays on which the passing mark travels are the original
rays of $Q^n$, and the as yet uncrossed suffix retains the original
choices. The forward action on the position and hyperplane is
$R_{P_r}\cdots R_{P_1}$ and the inverse is
\[
                           R_{P_1}\cdots R_{P_r} .
\]
Every reflection here is computed at an original contact.

\medskip\noindent\textit{Case II. $A_0$ supplies the flat.}
Write $P$ and $P'$ for the positions of $A_0$ and $A'$, respectively.
The passing mark moves in its flat $F_P\subset H_P$.
Its hyperplane is invariant in the elementary interchange and hence
across all $r$ constituents. At each step the transported point is the
intersection of the original ray $L_j$ with $H_P$. In particular
\[
 P'=L_{\rm out}\cap H_P,\qquad H_{P'}=H_P,\qquad
 P=L_{\rm in}\cap H_{P'} .
\]
The forward intersections are transverse by the interchange theorem.
The inverse denominator is nonzero by the original $A_0$ incidence.
Neither direction uses data of $M'$.
\end{proof}

\subsection{Dependence at two free ends}
For a mark $A$ on a given line let $y_A$ denote its height in any
admissible chart. Changing this parameter is rational over the line
coordinates. Two tuples are \emph{mutually algebraic over} a field if
each is algebraic over the field with the other adjoined.

\begin{lemma}\label{lem:twoends}
Let $V$ be reduced. Suppose $A_0,B$ are nonalgebraic marks on the
initial and final rays of $V$, separately free with transcendental
heights over $E_V$, and $y_B$ algebraic over $E_V\jet_{A_0}$. Then
$\first_{A_0}$ and $\first_B$ are mutually algebraic over $\Lambda(V)$.
\end{lemma}

\begin{proof}
First note the symmetric full-field statement
\begin{equation}\label{eq:bothends}
   E_V\jet_{A_0}\jet_B\ \text{is finite over both }
                       E_V\jet_{A_0}\ \text{and } E_V\jet_B .
\end{equation}
Finiteness over the first follows from Proposition~\ref{prop:incidence}.
If $y_{A_0}$ were transcendental after adjoining $B$, the incidences
would join freely in that order and hence in reverse order as well.
Indeed, for the two incidence fields tensor each over its own line field
with $E_V$ and tensor the results over $E_V$. Separate freeness followed
by freeness of the second adjunction gives injectivity of multiplication
on this product, by embedding the first product in its fraction field.
By associativity and localization at the nonzero elements of the other
one-end product, this gives the reverse injection
\cite[\S 1.5]{PW}. Since $y_B$ is transcendental over its bare ray,
this contradicts dependence. The dichotomy gives~\eqref{eq:bothends}.

We induct on the number of letters of $V$. If it is empty, the marks
are on the same ray. Lemma~\ref{lem:common} forces equality of the
positions. Their tangent hyperplanes agree by differentiating the
positions and using rank $m$. This proves the assertion in that case.

Let $V$ be nonempty. Regard the end marks as reflections by adding
their outside reflected rays. This gives a regular formal word by
reversibility. If $A_0 V B$ were reduced, Theorem~\ref{thm:reduced} would make
the height of $B$ transcendental over $E_V\jet_{A_0}$, contradicting
\eqref{eq:bothends}. This proves nonreduction. We now use the
reversible transports of Section~\ref{sec:operations}.
Follow a finite sequence of interchanges leading to a reduction, up
to but not including the first operation involving an endpoint.
Such an operation must occur since $V$ is reduced. All preceding
operations are internal interchanges. They preserve $E_V$ and its
bounding rays, keep the middle reduced by reversibility, and change
$\Lambda(V)$ only up to mutual algebraicity by Section~\ref{sec:transport}.
An endpoint cannot now cancel since equality with a neighboring position would
put its height in $E_V$. Nor can it merge as a power, since neither
endpoint is algebraic. Hence the first endpoint operation is an
\emph{interchange}.

By~\eqref{eq:bothends} we can reverse the path and exchange the roles
of the endpoints if needed. Denote the moving end by $A_0$ and the
current middle by $V=MU$, and put $G=E_U$. Thus $E_V=G\jet_M$, with
all constituents included for a power. If $M$ is algebraic this is a
finite extension. If $M$ is nonalgebraic, it is free over $G$ by
Theorem~\ref{thm:reduced} applied to $V$. It is then free even over
$G\jet_B$. Indeed $B$ is free over $G\jet_M$ and hence over $G$, so the same
tensor and localization argument gives freeness in the other order.

After the interchange the order is $M'A'U B$. The mark $A'$ is on the
original ray between $M$ and $U$. Its position belongs to
$E_V\jet_{A_0}$ by the rational transport, and is algebraic over
$E_V\jet_B$ by~\eqref{eq:bothends}. Yet $y_{A'}$ is transcendental
over $E_V$. Otherwise its first data would be algebraic there by
Proposition~\ref{prop:incidence}, and the inverse of
Lemma~\ref{lem:transport} over the \emph{old} $M$ would give algebraicity
of $y_{A_0}$ over $E_V$. Thus $A'$ is free over $E_V$ and over $G$.

We claim that $y_{A'}$ is algebraic over $G\jet_B$. This follows already
if $M$ is algebraic. Otherwise, if $y_{A'}$ were transcendental there,
$M$ and $A'$ would have separately transcendental heights over $G\jet_B$
on that very same ray. This background contains its line field and is
differential in the ray coordinates by reversal along $U$ and incidence
at $B$. All fields are in the original formal fraction field with the
same constants. But $y_{A'}$ is algebraic over $G\jet_B\jet_M$, so
Lemma~\ref{lem:common} would identify the two marks. Equality of their
positions as functions forces equality of all graph jets by the rank
$m$ coordinate change and successive differentiation. This is impossible
because the interchanged labels are distinct and transport preserves
them. The claim follows.

Thus $A',B$ are separately free over $G$ and dependent together.
Applying the symmetric argument of~\eqref{eq:bothends} again permits
induction on the shorter reduced $U$. Their first data are mutually
algebraic over $\Lambda(U)\subset\Lambda(V)$. By
Lemma~\ref{lem:transport} the first data of $A_0$ and $A'$ are mutually
algebraic over $\Lambda(V)$. Transitivity gives the conclusion for $V$,
and also for its order before the internal interchanges. This is why
both directions of the induction statement were required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:focal}]
Move the hyperplanes in $I$ to a final fixed isometry and reduce the
middle as in Section~\ref{sec:operations}, calling the resulting word
$W$. Absorb the final isometry into the coordinates of $B$ by its
inverse. This does not change the rank test or the algebraicity sought.
The reduced first data and rays are algebraic over the old ones. In these coordinates the original and reduced itineraries give
the same ray map. Differentiating that identity identifies their
differentials, so the pencil test uses the derivative of this particular
map. Symplecticity alone would give no such identification.
The differential has entries in $E_W$, using at most second derivatives and
rational ray charts. Normalizations and transverse frames in the pencil
test cost at most algebraic extensions. Applying Lemma~\ref{lem:pencil}
\emph{after} the reduction therefore gives
\begin{equation}\label{eq:middledep}
                    y_B\text{ algebraic over }E_W\jet_A .
\end{equation}
If $B$ is algebraic as a mirror, intersection with the generic last
ray and implicit differentiation of the hypersurface equation already
give its first data. Suppose henceforth that $B$ is nonalgebraic.

If $y_B$ is algebraic over $E_W$, choose the shortest suffix of $W$
over whose full field it is algebraic. This suffix is nonempty since
$y_B$ is transcendental over its bare ray. Write it as $A_0 V$. Its
first letter is nonalgebraic, for an algebraic letter would add only
a finite extension and contradict minimality. It is free over $E_V$
by Theorem~\ref{thm:reduced}, since the suffix is reduced. By minimality
and Proposition~\ref{prop:incidence}, $B$ is separately free over $E_V$.
Now Lemma~\ref{lem:twoends} applies; $\first_{A_0}$ is already among
the reduced first data.

If instead $y_B$ is transcendental over $E_W$, put $V=W$ and $A_0=A$.
Then $y_A$ must be transcendental over $E_W$ since a finite adjunction in
\eqref{eq:middledep} would contradict the assumption. Hence both ends
are nonalgebraic and separately free over $E_V$, and
Lemma~\ref{lem:twoends} again gives the conclusion, now with the original
first data of $A$. In both cases the intervening rays are rational in
the first input line and first data. Transitivity through the reduction
gives the asserted algebraicity over complex constants. For the real
entries the complex constant extension has degree at most two over the
corresponding real field, so the conclusion holds over real constants.
\end{proof}

\section{Induction and closure}\label{sec:closure}

\subsection{Restoring the first-data hypothesis}
We prove~\eqref{eq:triangular} for every prefix in the measured field.
The first contact is always selected. Suppose the assertion holds
through occurrence $p$. If the next contact satisfies~\eqref{eq:select},
select it. No new algebraicity assertion is needed. Otherwise let $A$
be an earlier selected contact conflicting with the new one $B$, and
let $I$ be the original word strictly between them.

The ray just before $B$ belongs to $D_p$, and the differential $S_I$ of
the intervening ray map has entries in $T$ for this prefix, by the
intersection rule~\eqref{eq:hit} and one differentiation
of~\eqref{eq:reflect}. All
ray cuts give equivalent rank tests by reversibility. In the measured
field the pencil test, Lemma~\ref{lem:pencil}, makes the position $P_B$
algebraic over $T$. No derivative of the reflection at $B$ has been
used. Apply Proposition~\ref{prop:prefix} to the prefix and include
the entries of $P_B$ as the additional list. Their first
phase derivatives agree with the measured ones. In particular the new
graph coordinates $X_B$ have rank $m$. For the new height $z_{B,0}$
solve
\[
      \dd z_{B,0}=\sum_a z_{B,e_a}\,\dd X_{Ba}
\]
on an invertible minor. The solution belongs to the differential field
and is the measured slope by uniqueness. In the plane it belongs to
$M$ by~\eqref{eq:planeinc}, and also to $F$ by the $C^2$ hypothesis,
hence to $F\cap M=H$. In higher dimensions the derivatives of $P_B$
belong to $R(P_B)$ by differentiating minimal equations over $T$,
since $\delta_t T\subset R$. Thus the slopes also lie in this measured
field. The full tangent identity and the rank defect at $A,B$ hold
in the model.

Take the Taylor model of Section~\ref{sec:taylor}, including the first
data through $B$ and the rays. The original rank defect persists as a
series identity. Section~\ref{sec:realize} gives the formal mirrors with
the recorded first data, so Theorem~\ref{thm:focal} makes the Taylor
image of $\first_B$ algebraic over the real constants and the images
of $s,\first_1,\ldots,\first_p$. By Lemma~\ref{lem:rank}, the same
relative algebraicity holds over $c$ for the original entries. Those
entries are measured germs in $F$, so this says
exactly that $\first_B$ is algebraic over $D_p$ there. This proves the
induction step. In particular we retain no higher-order data of the
auxiliary model. Each new step uses the measured table again with the
same differentiability $k(d)$.

\subsection{An oriented formal return}
Build the differential field once more, now for the entire prefix of
length $q$. Adjoin in the measured field the normalization of the initial
direction, using the sign of its last coordinate in the oriented chart.
This is at most a quadratic extension over $T$, so
Proposition~\ref{prop:prefix} applies. Propagate the unit vectors by
\eqref{eq:reflect}. Write $u_0$ for the incoming direction at $P_1$
and $u_i$ for the outgoing direction at $P_i$. The equality of the
last and initial oriented lines holds on the return set, hence in the
field. More explicitly, with $P_{q+1}=P_1$ set
\[
                \ell_i=(P_{i+1}-P_i)\cdot u_i .
\]
The exact measured identities and signs are
\begin{equation}\label{eq:polygon}
 \begin{gathered}
 u_i\cdot u_i=1,\qquad u_q=u_0,\qquad
 P_{i+1}-P_i=\ell_i u_i,\qquad \ell_i>0,\\
 (u_{i-1}-u_i)\cdot\dd P_i=0,\qquad |u_{i-1}-u_i|^2>0
                         \quad(1\le i\le q).
 \end{gathered}
\end{equation}
The input line equations in its chart also hold, and $\dd s$ is the
identity in phase coordinates. Include the positions, unit vectors,
first data and lengths among the finite Taylor generators. Retain all
strict signs in~\eqref{eq:polygon} and the initial orientation sign at
the center. The identities now hold as formal identities, not just to
bounded order.

\begin{remark}[Finite truncations]\label{rem:finite}
There is also a direct interpretation before real Taylor specialization.
For any fixed $j$ use the iterated phase derivatives divided by factorials
through order $j$ as polynomial coefficients. The unit, ray and chord
identities hold through degree $j$ and the normal identities through
degree $j-1$ by Leibniz, as in the finite test of~\cite[\S A.1]{PW}.
All constant terms and position first differentials are measured ones.
In higher dimensions, with unit normalization in the measured base, these finitely many
coefficients are rational expressions in finitely many independent
variables over that base. Assign real values to the variables avoiding
the zeros of the finitely many denominator polynomials. This is possible
over any infinite subfield, by induction in the variables. In the plane
the same argument uses the tower variables over $M$. The center
tests are unchanged. The finitely many required equalities and strict
conditions now hold simultaneously on a filter set. This is a statement
for each fixed truncation, not differentiability of the walls to all
orders or a countable intersection assertion. The all-order model in
the proof uses Lemma~\ref{lem:taylor} instead.
\end{remark}

\begin{proof}[Conclusion for the $C^{k(d)}$ part of Theorem~\ref{thm:main}]
By Section~\ref{sec:realize} these formal series start with all independent
line parameters and perform the prescribed transverse reflections on
real formal graphs. The final line is the initial one as an oriented
line by~\eqref{eq:polygon}. At the center the action with the identity
final isometry is
\[
 \sum_{i=1}^q(u_{i-1}-u_i)\cdot P_i
   =\sum_{i=1}^q u_i\cdot(P_{i+1}-P_i)
   =\sum_{i=1}^q |P_{i+1}-P_i|>0 .
\]
This contradicts Theorem~\ref{thm:formal}. Thus the regular fixed set
of every positive iterate has measure zero. Their countable union is
null, and the flow assertion follows from Section~\ref{sec:measured}.
\end{proof}

\section{Consequences for rough walls and exterior rays}\label{sec:consequences}

The proof uses the walls only at the prescribed contacts. In particular
we can dispense with the last positive flight that closes the polygon.

\begin{corollary}[Return to a line]\label{cor:exterior}
Under the hypotheses on formal optics of Theorem~\ref{thm:main},
consider countably many $C^{k(d)}$ mirror patches in $\R^d$.
The incident oriented lines admitting a nonempty finite word of
transverse reflections with positive intervening flights and the
same outgoing oriented line form a null set in line space.
\end{corollary}

\begin{proof}
Localize at the contacts by implicit intersection. The contact and
line parameters live in second countable spaces, so countably many
branches cover all such paths, even if intersections are not first
hits. On a branch of positive measure of returns the selection and
prefix arguments apply verbatim. For one reflection transversality
precludes unchanged direction. For $q\ge2$ keep $u_q=u_0$ and equality
of the lines, but require positive lengths only for $i<q$.
These equalities and signs transfer to the formal model. The action is
\[
 \sum_{i=1}^{q-1}\ell_i-u_0\cdot(P_q-P_1)
        =\sum_{i=1}^{q-1}\ell_i(1-u_0\cdot u_i)>0
\]
since the first reflection changes direction. This again contradicts
Theorem~\ref{thm:formal}.
\end{proof}

This is the finite-regularity counterpart of~\cite[\S 18.5]{PW}.
It includes the regular invisibility rays of Plakhov's problem,
which additionally require escape after the last hit
(\cite[\S 5.4, Definition~5.23 in the arXiv text]{Gl}).

\begin{corollary}[Planar walls]\label{cor:rough}
Under the five formal-optics assumptions of Theorem~\ref{thm:main},
let a bounded planar domain have Lipschitz boundary. On countably
many measurable pieces of the boundary suppose the graph height
and its slope admit $C^1$ representatives in graph coordinates.
The regular periodic states visiting the complement at most once
in a period form a null set on the section and for the flow.
Only transverse collisions at differentiability points are counted.

In particular the full regular periodic set is null if, up to
arclength zero, the boundary is covered by countably many $C^2$
curve pieces with matching tangents. This includes $C^{1,1}$
boundaries and all bounded convex planar domains.
\end{corollary}

\begin{proof}
On a Lipschitz graph $p(x)=(x,f(x))$ and with direction
$u=(\cos\phi,\sin\phi)$ the incident line has coordinates
$(\phi,p(x)\cdot u^\perp)$. This is a locally Lipschitz map with
absolute Jacobian $|p'(x)\cdot u^\perp|$, nonzero at transverse hits.
Consequently null sets map to null sets, and preimages of null sets on
the transverse locus are null by the area formula~\cite{EG}. Reflection
at a given $x$ acts on angles by an isometry, so preserves the product
measure class by Fubini. These facts apply in both directions, without
differentiating the normal. In particular lines with any specified
finite number of prior transverse reflections before a hit in a
specified arclength-null set are null. Start at that set with all
angles and propagate backwards, using the preimage and image assertions
at each step. Countably many charts suffice. These families are
measurable in the completed measures. One may take Borel pieces
up to null sets and project the Borel conditions on the finite
list of contacts and directions. An open flight lies in the
domain precisely when every closed subsegment away from its ends
does, which can be tested on a countable exhaustion.

First suppose every contact is on one of the specified pieces.
On each piece write $f,g$ for $C^1$ representatives of the height
and slope. We have $f'=g$ almost everywhere there by differentiation
at density points. Discard the exceptions as above. We explain why
the planar proof of Corollary~\ref{cor:exterior} still applies
even though $f'=g$ need not hold off the piece.

Intersect with the graph of $f$ and reflect using the normal
$(-g,1)$. This is a local $C^1$ diffeomorphism of lines at the
prescribed hit. Indeed both incident and outgoing lines are transverse
to the graph there, and reversing the construction gives the inverse.
These maps supply the same countable branch cover and the rank-one
position maps used in Section~\ref{sec:measured}. In the measured
pencil test the column $(C,D)^{\mathsf T}$ is nonzero simply by
invertibility, since $m=1$. Use $z_0=f$, $z_1=g$ and $z_2=g'$ at
the contact. The identities $\dd z_0=z_1\dd X$ and
$\dd z_1=z_2\dd X$ hold on the measured set. These are exactly the
graph identities used in Section~\ref{sec:plane} and in recovering
the next slope in Section~\ref{sec:closure}. The Taylor model
therefore produces genuine formal graphs by Section~\ref{sec:realize},
and the action contradiction is unchanged.

Now suppose a positive family has one remaining contact. Cut just
after it, using its graph coordinate $x$ and outgoing angle $\phi$.
Pass to a positive subset with fixed branches at the other contacts.
The height at the cut has a $C^1$ representative with matching
derivative on a positive piece by Rademacher, Lusin and Whitney,
as in Lemma~\ref{lem:implicit}. The incoming direction at the cut
is obtained by following all the other reflections. It is therefore
a $C^1$ function of $(x,\phi)$ on a neighborhood, using these
representatives. Discard the $x$ with null angular section,
then fix an angle with a positive section in $x$ by Fubini.
The difference of incoming and outgoing unit directions
is a nonzero normal on this section. Its vertical component is
nonzero in the graph chart, so the negative ratio of its horizontal
to vertical component gives a $C^1$ slope representative locally
in $x$. Keep all returns over this positive set of $x$ with
positive angular sections, which still gives positive measure by
Fubini. This reduces to the preceding case. All changes of cut
preserve null sets in both directions by the first paragraph.

Suspending a null set by bounded flight
times gives a null set by the Lipschitz flight parametrization.
Conversely a positive-measure set of regular starts would have positive
suspension by the nonvanishing Jacobian and the area formula.

For completeness, a convex boundary can locally be written, after
a rigid change of coordinates, as a Lipschitz convex graph. Its right
derivative is monotone and thus differentiable almost everywhere.
The same a.e. differentiability holds for the derivative of a
$C^{1,1}$ graph. At such a point $x$, writing $g$ for the chosen
derivative and $a=g'(x)$, we have
\[
 g(x+t)=g(x)+at+o(|t|),\qquad
 f(x+t)=f(x)+g(x)t+\tfrac12 at^2+o(t^2)
\]
by integration. The graph is differentiable there. Lusin and Egorov
give a countable cover up to null sets by compact sets with continuous
jets and uniform remainders. In the convex case the suprema for the
first remainder can be taken over rational increments by right
continuity. Whitney extension~\cite{Wh} produces the required $C^2$
graphs. At a point of unique support of a convex curve the tangent is
well defined. This completes the convex case of Theorem~\ref{thm:main}.
\end{proof}

\subsection{What two derivatives give in every dimension}

The return itself supplies additional regularity when the contact
projections are pairwise transverse. In this case we can use just the
action obstruction, without reducing any optical word.

\begin{theorem}[Returns without a focal pair]\label{thm:nonfocal}
Assume the formal path theorem, Theorem~\ref{thm:formal}.
In Corollary~\ref{cor:exterior} take $C^2$ mirrors in any dimension.
The incoming lines admitting such a return with
\begin{equation}\label{eq:pair}
             \rank\dd(X_i,X_j)=2m\qquad(i\ne j)
\end{equation}
form a null set. One may test only pairs among a designated set
of occurrences if all the remaining mirrors are $C^\infty$.
In particular, outside a null set, every regular periodic state
of a bounded $C^2$ billiard has a pair of distinct occurrences
in its least period where~\eqref{eq:pair} fails.
\end{theorem}

\begin{proof}
Suppose otherwise and fix a branch of positive measure, as in
Corollary~\ref{cor:exterior}. Use incoming line coordinates $s$ and
write $Y_i$ for the line after reflection $i$, so $Y_0=s$ and
$Y_q=s$ on the return set. All line and position maps are $C^1$.
Denote the designated indices by $I$, taking all indices by default.
If none are designated, designate any one occurrence.
Write $g_i=\nabla f_i$ and $H_i=Dg_i$ for slope and Hessian in
individual coordinates.

\smallskip\noindent\emph{Recovering each Hessian.}
In a single reflection the contact coordinate $X_i=\chi_i(Y_{i-1})$
is a $C^2$ function of the incoming line, by implicit intersection.
Write the outgoing line as
$G_i(Y_{i-1},g_i(X_i))$, where $G_i$ is $C^2$ with the slope treated
as an independent argument. At the given hits put
\[
 B_i=\partial_2 G_i,\qquad
 M_i=\partial_1 G_i+B_i H_i(X_i)D\chi_i,\qquad
 A_i=M_q\cdots M_{i+1}B_i .
\]
Here $M_i$ is the invertible single-reflection differential. The
matrix $B_i$ has full column rank. At fixed incoming line the
contact is fixed and the nonzero difference of incident and reflected
unit directions recovers the normal line, hence the slope, smoothly.
Consequently $A_i$ also has full column rank.

At density points $M_q\cdots M_1=\mathrm{Id}$. For any $i\in I$
solve this product for $M_i$. The other factors and their inverses
belong to the field generated by the piecewise $C^1$ phase field
$F_1$ and the other individual continuous fields $L_j^0$, $j\in I$,
$j\ne i$. Here and below use the germs of Section~\ref{sec:germs}.
Indeed the slope values are $C^1$ in phase, as are the Hessians
at the smooth occurrences. Left and right inverses of $B_i,D\chi_i$
therefore put $H_i(X_i)$ in the same field. By
Theorem~\ref{thm:products} its entries are individually piecewise
$C^1$. For if one entry were independent of $1$ over $J_i^1$,
the two would stay independent over that field of other factors
by clearing denominators in the tensor injection.

\smallskip\noindent\emph{The slope across gaps.}
A $C^1$ representative for the Hessian on a measured set does not by
itself give a $C^2$ representative for the slope. Put
\[
 R_i(x,x')=g_i(x')-g_i(x)-H_i(x)(x'-x).
\]
For two returns $s,t$ on a localized piece, with $s$ a density point,
\begin{equation}\label{eq:remreturn}
     \sum_{i\in I} A_i(s)R_i(X_i(s),X_i(t))=O(|s-t|^2).
\end{equation}
Indeed, with $\Delta$ denoting the increment from $s$ to $t$, Taylor
expansion of $\chi_i,G_i$ gives
$\Delta Y_i=M_i(s)\Delta Y_{i-1}+B_i(s)R_i+O(|s-t|^2)$.
All increments are $O(|s-t|)$ and the smooth occurrences have
quadratic remainder. Iterate and cancel $\Delta s$ by the return and
its first differential.

We spell out how the comparison in Lemma~\ref{lem:higher} applies
despite having only $C^1$ phase charts. Localize on pieces with the
individual $C^1$ Hessian representatives, so their increments on
compact marginals are Lipschitz. Thus~\eqref{eq:jets} for $p=1$,
$\theta=1$, $j=1$ holds for the slope. If its value estimate fails
on the uniform sections of Lemma~\ref{lem:implicit}, take the
maximizing pairs and scales of Lemma~\ref{lem:higher}, with
$r^2=o(\omega(r))$. In the coordinates $(X_i,y)$ subtract
\eqref{eq:remreturn} at the two endpoints $(x',y+rv)$ and $(x,y+rv)$
with the same base $(x,y)$. Both errors are $O(r^2)$ by local
Lipschitz continuity of the inverse chart. Multiply by $A_i(s)\trans$
and average as in~\eqref{eq:compare}. The $i$th term is the Gram
matrix times $R_i(x,x')$. After division by $\omega(r)$ all the
other terms tend to zero by the weak Taylor remainder estimate and
the $C^1$ change of variables of Section~\ref{sec:transverse}.
The continuous weights $A_i\trans A_j$ satisfy the same $L^1$
convergence, and discarded pairs cost $o(1)$ by the same uniform
bounds. This contradicts the positive lower bound for the Gram
matrix on the compact patch. Whitney extension and the last step
of Lemma~\ref{lem:higher} now give individual $C^2$ slope
representatives. The recursion for $Y_i,X_i$ makes these maps
piecewise $C^2$ as well.

\smallskip\noindent\emph{Closing under differentiation.}
Write $F_2$ for the piecewise $C^2$ phase field. On each piece the
new representatives have the original differentials almost everywhere,
so~\eqref{eq:pair} permits the $C^2$ form of Theorem~\ref{thm:products}.
Repeat the product argument with $F_2$. The coefficients
$\partial_1G_i,B_i,D\chi_i$ evaluated along the word are now in $F_2$.
For clarity, the intersection differential is given by~\eqref{eq:hit},
using only position, normal and line, and the remaining formulas are
smooth functions of these data. We obtain individual piecewise $C^2$
representatives of every $H_i$.

For $r\ge2$ write $g_i^{[r]}$ for the $r$th individual derivative
of the slope on pieces, starting with $g_i^{[1]}=H_i$. Suppose
the entries through $r-1$ have individual $C^2$ representatives.
The next entries are well defined and individually piecewise $C^1$,
by the full rank of $\dd X_i$ as in Section~\ref{sec:separate}.
Differentiate $M_q\cdots M_1=\mathrm{Id}$ a total of $r-1$ times,
one derivative at a time. This gives
\[
    \sum_{i\in I} A_i\, g_i^{[r]}(X_i)
                      (\dd X_i,\ldots,\dd X_i)\in F_2
                \quad\text{entrywise}.
\]
Indeed the highest individual derivative requires all $r-1$
differentiations to fall on a single $H_i$, each acting on the
outer function. Its first slot receives
$D\chi_i M_{i-1}\cdots M_1=\dd X_i$.
All other terms use slope entries through $r-1$ only.
To check this order count, the first differentials of line and
position variables use at most Hessians, and a derivative of an
individual entry adds one order and a factor $\dd X_i$.
Thus every intermediate formula has $C^2$ representatives on
pieces before the next differentiation. The smooth occurrences
contribute to $F_2$. Left inverses for $A_i$ and right inverses
for $\dd X_i$ over $F_2$ isolate each tensor over the field of
the other factors. The same injection gives individual $C^2$
representatives at order $r$.

In rational line charts the subfield of $F_2$ generated over $\Q$
by $s$, the lines, contacts, heights and all slope entries at every
site is therefore stable under phase differentiation, by~\eqref{eq:hit} and reflection. The
derivations commute by piecewise second differentiation. Adjoin the
initial unit normalization as in Section~\ref{sec:closure}. Each assertion
uses only finitely many germs. No common piece for infinitely many
derivatives is required. Lemma~\ref{lem:taylor} and
Section~\ref{sec:realize} now give a full formal return, with the signs
of the intervening flights preserved. Here we need no transfer of
algebraicity back to the table. The positive action in
Corollary~\ref{cor:exterior} contradicts Theorem~\ref{thm:formal}.
\end{proof}

\pagebreak[3]
\begin{remark}[The second variation at $C^2$]
The distinction between first and second data is already visible in
the stationary length equations. Write $P_i=p_i(X_i)$ and let $u_i,\ell_i$ be the chord
directions and lengths. At a density point of a return set the derivative
of the zero gradient of cyclic length gives the length Hessian applied
to the stacked $\dd X_i$ equal to zero. In a phase direction $v$ put
$h_i=\dd X_i\,v$, $w_i=\dd p_i\,h_i$. Pairing with the same variation
gives
\[
 \sum_i\frac{|\operatorname{proj}_{u_i^\perp}(w_{i+1}-w_i)|^2}{\ell_i}
 +\sum_i (u_{i-1}-u_i)\cdot \dd^2 p_i[h_i,h_i]=0 .
\]
Indeed the Hessian of the norm at $\ell_i u_i$ is the transverse
projection divided by $\ell_i$, and the change of the endpoint charts
gives the second sum. The shape fields can be merely continuous.
In one graph variable Theorem~\ref{thm:products} allows their free
differential extension subject to the measured field relations.
In several graph variables one must also enforce equality of mixed
derivatives. This is where the argument still uses higher regularity.
\end{remark}

\begin{remark}[A restriction on prolonging measured slopes]\label{rem:obstruction}
Even for one graph, retaining all measured slope differentials
can obstruct commutation in two graph variables. By the higher-order
Lusin theorem of Francos, in the form of~\cite[Lemma~2.1, parts (1)--(2)]{HM},
there are a $C^2$ function $f$ on the unit square and a compact subset
of positive area on which
\[
                  f_{xx}=0,\qquad f_{xy}=x,\qquad f_{yy}=0 .
\]
Indeed one may prescribe the three measurable second derivatives
on a compact set of arbitrarily large relative area. Take the graph
over that set and allow an open set of transverse directions.
In these contact coordinates the measured slope $p=f_x$ satisfies
$\dd p=x\,\dd y$. If commuting phase derivations preserved this
identity, applying two of them and subtracting would give
$\dd x\wedge\dd y=0$, contrary to the rank of the position map.
Thus the one-variable construction cannot extend unchanged to
arbitrary measured patches of $C^2$ surfaces. The example imposes
no return condition.
\end{remark}

\section{Scope of verification}\label{sec:checks}

All the arguments above are analytic or algebraic. A separate Lean~4
development checks parts of the earlier tree construction, the
pencil calculation under its matrix hypotheses, Taylor and dependence
arguments with their field inputs, and the one- and two-hit cases.
Its general implication assumes a measured lift, formal realization of
mirrors, a cyclic zero-action hypothesis and a suspension formula.
Deriving Theorem~\ref{thm:main} from the five optical inputs
lies outside that verification.
The transverse product theorem, the planar construction, the
two-variable cutoff, the rough-wall argument and
Theorem~\ref{thm:nonfocal} are proved on paper.

Exact finite checks illustrate the cone arguments for $m=1,2,3$
at $u=4$ and the two-variable block count. One other check explains
why a rank defect needs attention. In two transverse directions take
the unit-flight matrices
\[
 M_\kappa=\begin{pmatrix}1&1\\-2\kappa&1-2\kappa\end{pmatrix},
 \qquad \kappa=1,\tfrac12 .
\]
Then $M_1^2=M_{1/2}^3=-I$ and both twelfth powers equal $I$.
After two steps the pencil blocks are $C=\operatorname{diag}(0,1)$
and $D=-I$, with determinant $(-t)(1-t)$. Thus even an identity
linearized return allows partial focusing along the way. The
cubic check uses the four monomials of $T(X+aY)$ for a binary
cubic $T$. Their supports are disjoint by degree in each pair
$(X_j,Y_j)$. Grouping by total $Y$-degree and dividing out the nonzero
binomial factors gives four copies of $(1,a,a^2,a^3)^{\mathsf T}$.
Thus the pullbacks have joint rank $16$ at $a=0,1,-1,1/2$ and
rank $12$ if the last slope is replaced by $1$.
None of these finite examples is used as a premise.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\end{document}